\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\ch}{\left(\frac p3\right)}
\allowdisplaybreaks[1]
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 27, 2026}
\title[Franel and Catalan sums at prime powers]{Franel and Catalan supercongruences at arbitrary prime-power heights}
\hypersetup{pdftitle={Franel and Catalan supercongruences at arbitrary prime-power heights},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We prove the seven assertions in Conjecture 61 of Z.-W. Sun. For a cubic Franel polynomial and a weighted Catalan sum, two substitutions in Laurent series give the square and cubic normalizations for arbitrary positive multipliers. Finite logarithms and dilogarithms evaluate the Franel corrections. For the Catalan sum we obtain the first Bernoulli term from a harmonic identity in six residue classes. An exact rational certificate verifies the finite identity. A comparison of coefficients then propagates this term to every prime-power height. We give a second derivation using a bivariate cubic coefficient and a different rational certificate.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and main results}
In Conjecture~61 of Z.-W. Sun \cite{list}, a cubic Franel polynomial and a weighted Catalan sum share a divisibility problem. Replacing a length $n$ by $pn$ produces a discrepancy divisible by a fixed power of $p$. The conjecture asks in addition for a factor of $n^2$ or $n^3$ in the local ring, and in the Catalan case specifies the next digit along the entire sequence of prime powers.

Unless otherwise stated $p>3$ is prime. Write $h=(p-1)/2$,
$q_p(u)=(u^{p-1}-1)/p$ for $p\nmid u$, and use the Legendre symbol
$\ch$, which is zero when $p=3$. Set $B_j=\binom{2j}j$ and
$H_k^{(s)}=\sum_{i=1}^{k}i^{-s}$. We use $\mathcal B_j$ for the
Bernoulli numbers with $\mathcal B_1=-1/2$, and $B_j(x)$ for the
Bernoulli polynomials. Define
\[
 f_r(k,t)=\sum_{j=0}^k\binom kj^r t^j,\qquad
 F(k)=f_3(k,-8),\qquad G(k)=\sum_{j=0}^k\binom kj^2(6j+1)\frac{B_j}{j+1}.
\]
The quotient $B_j/(j+1)$ is the $j$th Catalan number. Write
$s_n=\sum_{k=0}^{n-1}(-1)^kF(k)$.

\begin{introtheorem}[Franel sums]\label{mainF}
For every odd prime $p$ and positive integer $n$,
\[
 s_{pn}-\ch s_n\in p^2 n^2\Zp,\qquad
 \sum_{k=1}^{p-1}\frac{(-1)^k F(k)}k\equiv-6q_p(2)\pmod p.
\]
For $p>3$ we also have
\begin{align*}
 s_p&\equiv\ch-\frac{p^2}{12}B_{p-2}(1/3)\pmod{p^3},\\
 \sum_{k=0}^{p-1}(-1)^k F(k) H_k^{(2)}
 &\equiv B_{p-2}(1/3)\pmod p.
\end{align*}
\hfill\hyperref[strong61]{\textup{Normalization}}\quad\hyperref[first61ii]{\textup{Prime evaluations}}
\end{introtheorem}
\begin{introtheorem}[Catalan sums]\label{mainG}
For each prime $p>3$ and all positive integers $n,r$,
\begin{align*}
 \sum_{k=n}^{pn-1}G(k)&\in p^3 n^3\Zp,\\
 \sum_{k=0}^{p-1}G(k)H_k^{(2)}&\equiv\frac53p\mathcal B_{p-3}\pmod{p^2},\\
 \frac1{p^{3r}}\sum_{k=p^{r-1}}^{p^r-1}G(k)&\equiv-\frac43\mathcal B_{p-3}\pmod p.
\end{align*}
\hfill\hyperref[strongG]{\textup{Normalization}}\quad\hyperref[oneG61]{\textup{First digit}}\quad\hyperref[allG61]{\textup{All heights}}
\end{introtheorem}

There is also a short test for the congruences before division by the multiplier. We give this test separately to identify the additional work required at $p\mid n$.
For an integer sequence $u$ and integer $\lambda$ define the discrepancy
\[
 D(n)=\sum_{k=0}^{pn-1}u(k)-\lambda\sum_{k=0}^{n-1}u(k).
\]
\begin{introtheorem}\label{C}
For each row of the table at a fixed prime, $D(n)\equiv0\bmod p^e$ for every $n\ge1$ if and only if it holds for $1\le n\le m$.
\[
\begin{array}{llccc}
\toprule
\text{Source in \cite{list}}&u(k)&\lambda&e&m\\
\midrule
(4.11)&(-1)^kF(k)&\ch&2&3\\
(4.12),\quad\text{first sum}&G(k)&1&3&4\\
\bottomrule
\end{array}
\]
\hfill\hyperref[blocks]{\textup{First row}}\quad\hyperref[catalan]{\textup{Second row}}
\end{introtheorem}

\section{Proof strategy and dependencies}
The two short tests use linear relations among the moments of a single block. To recover the full normalizations we change variables separately in two Laurent series. For the Franel sum this gives a coefficientwise statement with the square of a greatest common divisor. For the Catalan sum it reduces the computation to rational functions with binomial denominators. The prime-length calculations use different methods.
Proposition~\ref{strong61} proves (4.11) at every odd prime for every $n\ge1$. The proof lifts the congruence for a two-variable Laurent polynomial to precision $p^{2+2v_p(n)}$ at its constant term. Proposition~\ref{strongG} gives the cubic analogue for the first sum of (4.12) using a second substitution. Propositions~\ref{first61ii}, \ref{h261} and \ref{p361} prove all three formulas for $F$ in part (ii). Propositions~\ref{harmG}, \ref{oneG61} and \ref{allG61} prove
the two refinements for $G$. First a finite harmonic identity
determines the correction at length $p$. A coefficient calculation
then shows that the mixed terms cancel the entire change in the
cubic term at greater heights. Together these results cover the
seven assertions of Conjecture~61. Section~\ref{altproof} gives a second proof of the last two formulas of Theorem~\ref{mainG}. It shares the cubic normalization and the harmonic reduction with the first proof, then evaluates a different coefficient and uses a different propagation argument.

\begin{center}
\begin{tikzpicture}[font=\small,>=Stealth,box/.style={align=center,draw=black!58,
  rounded corners=1.25pt,text width=58mm,inner sep=4pt,minimum height=10mm},
  input/.style={box,dashed,draw=citeblue},result/.style={box,draw=black!62,fill=black!6}]
\node[box] (n00) at (-3.48,-0.0){Nodal curve and finite logarithm\\Proposition \ref{nodal61}};
\node[box] (n01) at (3.48,-0.0){Catalan moments and substitution\\Lemma \ref{moments}, Proposition \ref{strongG}};
\node[box] (n10) at (-3.48,-1.56){Coefficientwise square bound\\Proposition \ref{strong61}};
\draw[->] (n00) -- (n10);
\node[input] (n11) at (3.48,-1.56){Weighted Ap\'ery evaluation \cite{SunApG}\\Harmonic reduction \ref{harmG}};
\draw[->] (n01) -- (n11);
\node[box] (n20) at (-3.48,-3.12){Dilogarithm and cubic digit\\Propositions \ref{h261} and \ref{p361}};
\draw[->] (n10) -- (n20);
\node[box] (n21) at (3.48,-3.12){Rational certificate and propagation\\Propositions \ref{oneG61} and \ref{allG61}};
\draw[->] (n11) -- (n21);
\node[result] (n30) at (-3.48,-4.68){Four Franel formulas\\Theorem \ref{mainF}};
\draw[->] (n20) -- (n30);
\node[result] (n31) at (3.48,-4.68){Three Catalan formulas\\Theorem \ref{mainG}};
\draw[->] (n21) -- (n31);
\end{tikzpicture}
\end{center}
\section{Prime blocks for Franel polynomials}\label{blocks}
Write $H_i=\sum_{s=1}^i1/s$, with $H_0=0$.
\begin{lemma}\label{factor}
Let $a\ge b\ge0$ and $0\le i,j<p$. Then
$\binom{pa}{pb}\equiv\binom ab\bmod p^3$.
For $j\le i$,
\[
 \binom{pa+i}{pb+j}
 \equiv\binom ab\binom ij\bigl(1+p\{aH_i-bH_j-(a-b)H_{i-j}\}
                  +p^2Q_{ij}(a,b)\bigr)\pmod{p^3},
\]
where $Q_{ij}$ is homogeneous quadratic over $\Zp$. For $j>i$ the binomial coefficient is congruent modulo $p^2$ to
$p(a-b)\binom ab\,(-1)^{j-i-1}i!(j-i-1)!/j!$.
\end{lemma}
\begin{proof}
In each complete block the product of the terms $pv+s$, $1\le s<p$, is $(p-1)!$ modulo $p^3$. Indeed $\sum_{s<p,\,s>0}1/s^2\equiv0\bmod p$ by summing powers, and pairing $s$ with $p-s$ gives $H_{p-1}\equiv0\bmod p^2$. Extracting multiples of $p$ from the factorials proves the first assertion. For $j\le i$ the remaining ratio after extraction of $\binom ij$ is
\[
 \frac{\prod_{s=1}^i(1+pa/s)}
 {\prod_{s=1}^j(1+pb/s)\prod_{s=1}^{i-j}(1+p(a-b)/s)} .
\]
Expand to the indicated precision. For $j>i$ the complementary factorial contributes
$\prod_{s=0}^{j-i-1}(p(a-b)-s)$ in the numerator. If $a=b$ both sides are zero. Otherwise the first factor provides $p(a-b)$ and the other factors may be reduced modulo $p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C}, first row]
Put $f_a=f_r(a,t)$ and $e_a=\sum_{b=0}^a b\binom ab^r t^b$ for $r=3,t=-8$.
Write $u(k)=\epsilon^k f_r(k,t)$ with $\epsilon=-1$ and $\lambda=\ch$. For each $a\ge0$ the quantity
\[
 \epsilon^a\bigl(D(a+1)-D(a)\bigr)
 =\epsilon^a\left(\sum_{i=0}^{p-1}u(pa+i)-\lambda u(a)\right)
\]
is modulo $p^2$ a linear combination of $f_a,af_a,e_a$ with coefficients independent of $a$. Indeed terms $pb+j$ with $j>i$ disappear because $r\ge2$. In the remaining terms Lemma~\ref{factor} gives an affine expression in $a,b$ after the factors $\binom ab^r t^b$ are extracted. Here $t^{pb+j}\equiv t^bt^j(1+pb q_p(t))\bmod p^2$ since $p\nmid t$, and $\epsilon^{pa+i+a}=\epsilon^i$. Summing over $i,j,b$ gives the assertion.

The determinant of the three columns at $a=0,1,2$ equals
\[
 (1+t)(2^rt+2t^2)-2t(1+2^rt+t^2)=(2^r-2)t(1-t).
\]
It is a unit for $(r,t)=(3,-8)$ and $p>3$. As $D(0)=0$, the first $m$ zero values force the first $m$ differences to vanish, whence all coefficients vanish modulo $p^2$. Telescoping proves sufficiency. Necessity is immediate.
\end{proof}

\subsection{A uniform congruence for the cubic Franel sum}\label{sec:nodal61}
The first row of Theorem~\ref{C} admits a uniform proof. Here the
two-variable constant term contains a rational curve with a node.
A change of variables on this curve evaluates the finite logarithm
that enters the second digit.

\begin{proposition}\label{nodal61}
For every odd prime $p$ and every $n\ge1$ one has
\[
 \sum_{k=0}^{pn-1}(-1)^kF(k)
 \equiv \ch\sum_{k=0}^{n-1}(-1)^kF(k)\pmod{p^2}.
\]
In particular this proves \cite[(4.11)]{list} whenever $p\nmid n$.
\end{proposition}

We first prove the result for $p>3$. Use independent variables $a,b$ and
put $c=(ab)^{-1}$. Set
\[
 R=(2a-1)(2b-1)(2c-1),\qquad f=1-R,\qquad D=f^{-1}.
\]
The constant term of $R^k$ is $(-1)^kF(k)$ since the three binomial
indices must agree. Write $s_n=\operatorname{CT}\sum_{k=0}^{n-1}R^k$.
For a series $G$ define $G^{[p]}=G(a^p,b^p)$ and
\[
 \mathcal C G=\sum_{i,j}[a^{pi}b^{pj}]G\,a^i b^j,\qquad
 \mathcal C(G^{[p]}H)=G\,\mathcal C H .
\]
The series we use lie in $\Zp((b))((a^{-1}))$. Indeed the leading term
of $f$ at $a=\infty$ is $(4b-2)a$ with $4b-2$ invertible in $\Zp[[b]]$.
Thus inversion and reduction of coefficients commute. Identities involving
only Laurent polynomials are independent of this choice of expansion.

Write $\chi=\ch$, $q=q_p(2)$ and $\ell(x)=\sum_{j=1}^{p-1}x^j/j$.
Modulo $p$ the basic polynomial identity is
\[
 \ell(x)\equiv\frac{1-x^p-(1-x)^p}{p}.
\]

\begin{lemma}\label{finite61}
Modulo $p$ one has
\[
 \mathcal C(f^{p-1})=\chi,\qquad
 \mathcal C\big(f^{p-1}\ell(2a)\big)=-2\chi q a .
\]
The second formula holds also with $b$ or $c$ in place of $a$.
\end{lemma}
\begin{proof}
Write
\[
 f=A b+B+C/b,\qquad A=4a-2,\quad B=-6-2a+4/a,\quad C=4-2/a .
\]
Put $Q=a^2-8a+4$ and $h=(p-1)/2$. Then
\[
 \Delta=B^2-4AC=4(a-1)^2Q/a^2,\qquad
 [b^0]f^{p-1}\equiv \Delta^h\equiv a^{1-p}(a-1)^{p-1}Q^h\pmod p.
\]
For the first congruence compare coefficients of $(AC)^j B^{p-1-2j}$,
using $\binom{p-1}{2j}\binom{2j}j\equiv(-4)^j\binom hj$.
Since all $b$-exponents are strictly between $-p$ and $p$, this is
the only slice contributing to either Cartier extraction.

For $L=1$ or $L=\ell(2a)$ the possible exponents of $a$ after extraction
are $0,1$, with $1$ absent for $L=1$. The sum of the two coefficients is
$Q(1)^hL(1)=\chi L(1)$. Indeed $(a-1)^{p-1}=\sum_{j=0}^{p-1}a^j$
in $\Fp[a]$, so each monomial of $Q^h L$ contributes once. We used
$(-3)^h=\chi$ by quadratic reciprocity. This proves the first formula.
For $L=\ell(2a)$ the sum of the coefficients is $-2\chi q$.

It remains to check that the coefficient of $a$ is this entire sum.
At infinity choose the square root of $Q$ with leading term $a$. Then
\begin{align*}
 [a^{2p-1}](a-1)^{p-1}Q^h L
 &=[a^{-1}]\frac{L}{(a-1)\sqrt Q}\\
 &=-\operatorname{Res}_{a=\infty}\frac{L\,da}{(a-1)\sqrt Q}.
\end{align*}
Indeed $(a-1)^p(\sqrt Q)^p=a^{2p}(1+O(a^{-p}))$ in characteristic
$p$, and $L$ has degree at most $p-1$. Parametrize this branch by
\[
 a=4+t+3/t,\qquad \sqrt Q=t-3/t,\qquad
 \frac{da}{(a-1)\sqrt Q}=\frac{dt}{t^2+3t+3}.
\]
The involution $t\mapsto3/t$ exchanges zero and infinity, fixes $a$
and negates the differential. Thus the required coefficient equals
$\operatorname{Res}_{t=0} \ell(2a)\,dt/(t^2+3t+3)$.

Take a primitive cube root of unity $\omega$ in an unramified extension
of $\mathbb Q_p$. Write $\alpha=\omega-1$, $\beta=\omega^2-1$ and
$\delta=\alpha-\beta$, so $\alpha\beta=3$, $\delta^2=-3$.
The roots of $t^2+3t+3$ are $\alpha,\beta$.
Let $N(t)$ be the strictly negative Laurent part of $\ell(2a)$ in $t$.
Partial fractions show that the required residue is
\[
 -\frac{N(\alpha)-N(\beta)}{\delta}.
\]
From $2a=2(t+1)(t+3)/t$ and $2a-1=2(t+3/2)(t+2)/t$ we get
\[
 N(t)=6 t^{-p}\big(\ell(-t)+\ell(-t/3)
                    -\ell(-2t/3)-\ell(-t/2)\big)\pmod p .
\]
Indeed expand $\big(1+(2a-1)^p-(2a)^p\big)/p$ and use
$(t+d)^p\equiv t^p+d^p-pd^p\ell(-t/d)\bmod p^2$.
The lowest terms $6^p t^{-p}$ cancel before division.

For clarity, in the valuation ring evaluate the four logarithms by the
same binomial identity before reducing. One obtains
\[
 N(\alpha)\equiv \frac6p\left[
 K+\frac{\alpha^p-\omega^{2p}-\omega^p}{3^p}
             -\frac{\delta^p}{6^p}\right]\pmod p,\qquad
 K=1+3^{-p}-(2/3)^p-2^{-p}.
\]
Indeed, substituting $d=1,3,3/2,2$ in $(1+\alpha/d)/\alpha$ gives
$-\alpha/3$, $\omega^2/3$, $-\omega/3$ and $-\delta/6$, respectively.
Interchanging $\alpha,\beta$ exchanges $\omega,\omega^2$ and negates
$\delta$. Since $\alpha=-\delta\omega^2$, $\beta=\delta\omega$,
we have $\alpha^p-\beta^p=\delta^p$. Hence
\[
 N(\alpha)-N(\beta)
 \equiv\frac{6\delta^p}{p3^p}(1-2^{1-p})
 \equiv 2\delta^p q\pmod p .
\]
The residue is $-2\chi q$, since $\delta^{p-1}=(-3)^h$.
Finally, permutations of $a,b,c$ act by invertible integral monomial
changes, so commute with $\mathcal C$ on Laurent polynomials.
\end{proof}

\begin{lemma}\label{eig61}
With $p>3$ one has $\mathcal C D\equiv s_p D\bmod p^2$ and
\[
 \mathcal C\big(D(1-R^{pn})\big)\equiv s_p D(1-R^n)\pmod{p^2}
 \qquad(n\ge1).
\]
\end{lemma}
\begin{proof}
Put $E=(R^p-R^{[p]})/p$. We claim $\mathcal C(DE)\equiv0\bmod p$.
Indeed
\[
 E\equiv\sum_{\mathrm{cyc}}(2q a^p+\ell(2a))(2b^p-1)(2c^p-1)
 \pmod p
\]
by multiplying the three expansions modulo $p^2$. Since $D\equiv D^{[p]}f^{p-1}\bmod p$, the claim follows
term by term from Lemma~\ref{finite61}.

The congruence $f^{[p]}-f^p\equiv p(E+\ell(R))\bmod p^2$ now gives
\[
 f\,\mathcal C D
 =\mathcal C(f^{[p]}D)
 \equiv\mathcal C(f^{p-1})+p\sum_{k=1}^{p-1}\mathcal C(DR^k)/k
 \pmod{p^2}.
\]
The first term on the right is constant over $\Zp$, since the two
exponents in $f^{p-1}$ have absolute value at most $p-1$.
Moreover $\mathcal C(DR^k)=\mathcal C D-s_k$ for $1\le k\le p$ by
the same support bound applied to $D(1-R^k)=\sum_{i=0}^{k-1}R^i$.
As $\sum_{k=1}^{p-1}1/k\equiv0\bmod p$, the displayed expression
is constant modulo $p^2$. Also
\[
 s_p=\mathcal C\big(D(1-R^p)\big)=f\,\mathcal C D-p\,\mathcal C(DE)
 \equiv f\,\mathcal C D\pmod{p^2}.
\]
For general $n$, expand $(R^{[p]}+pE)^n$ through the linear term and
use the same vanishing of $\mathcal C(DE)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{nodal61}]
It remains to identify $s_p$ modulo $p^2$. Take the $b^0$ slice of
the series $D$ in the specified expansion and set $u=1/a$. With the
notation of Lemma~\ref{finite61}, we have
\[
 d(u)=\sum_{j\ge1} d_j u^j=[b^0]D
 =\frac1B\sum_{k\ge0}\binom{2k}k(AC/B^2)^k
 =-\frac{a}{2(a-1)\sqrt Q}.
\]
The expansion follows by taking the constant term of the geometric
series in $-(Ab+C/b)/B$. Here $AC/B^2$ has positive $u$-order and
the sign at infinity is fixed by $d_1=-1/2$.
Use again $a=4+t+3/t$ with $t\sim a$ and put
$W(u)=(t-\alpha)/(t-\beta)$. This belongs to $1+u\mathcal O[[u]]$
for $\mathcal O=\Zp[\omega]$, since $t=(a-4+\sqrt Q)/2$. The
differential identity of Lemma~\ref{finite61} now gives
\[
 2\delta\,d(u)=u\,\frac{d}{du}\log W(u).
\]
Let $\sigma$ be the lift of Frobenius on $\mathcal O$, with
$\sigma(\omega)=\omega^p$, so $\sigma(\delta)=\chi\delta$.
The quotient $W(u)^p/(\sigma W)(u^p)$ belongs to
$1+pu\mathcal O[[u]]$, and its formal logarithm belongs to
$pu\mathcal O[[u]]$ by expansion. The coefficient of $u^{pj}$ in
that logarithm is $2\delta(d_{pj}-\chi d_j)/j$. Thus
\[
 d_{pj}\equiv\chi d_j\pmod{pj\mathcal O}\qquad(j\ge1).
\]
In particular $d_p\equiv\chi d_1\bmod p$ is a unit and
$d_{p^2}\equiv\chi d_p\bmod p^2$. On the other hand,
Lemma~\ref{eig61} gives $d_{p^2}\equiv s_p d_p\bmod p^2$.
Cancelling $d_p$ proves $s_p\equiv\chi\bmod p^2$. Taking the constant
term in the second identity of that lemma finishes the proof for $p>3$.

For $p=3$ substitute $-8\equiv1\bmod9$ in $F$. The expansion of
Lemma~\ref{factor} through order one in $p$ remains valid because
$H_2\equiv0\bmod3$. Symmetry at $t=1$ gives $2e_a=af_a$ in the notation
of Section~\ref{blocks}, so the two-column argument there applies.
The determinant is $2$, a unit. Direct summation gives $s_3=9$
and $s_6=-46584$, both zero modulo nine.
\end{proof}

\subsection{The full square normalization at every height}\label{height61}
We now prove (4.11) including the division by $n^2$. The proof below is
independent of the preceding calculation with a finite logarithm. It
also applies to coefficients other than the constant term.

Use independent variables $x,y$, and write
\[
 R=(2x-y)(2y-1)(2-x)/(xy),\qquad
 s_n(i,j)=[x^iy^j]\sum_{k=0}^{n-1} R^k.
\]
Here $x=ab$, $y=b$ in the notation above, a unimodular monomial
change, so $s_n(0,0)=\sum_{k<n}(-1)^k F(k)$.

\begin{proposition}\label{strong61}
For every odd prime $p$, every $n\ge1$ and all integers $i,j$, one has
\[
 s_{pn}(pi,pj)-\ch s_n(i,j)
 \in p^2\gcd(n,i,j)^2\Zp.
\]
In particular Sun's congruence \cite[(4.11)]{list} holds for every
positive multiplier.
\end{proposition}

\subsubsection*{A pencil through the node}
Put
\[
 t=x-1,\quad k=\frac{y-1}{x-1},\quad
 L=k^2-k+1,\quad M=k(2-k),\quad v=2k-1.
\]
Direct expansion yields
\[
 xy(1-R)=2t^2(L+Mt),\qquad
 u=L/t+M,\quad B_1=(1-k)(2k-1),\quad Z=u/B_1.
\]
For $\omega=dx\wedge dy/(xy(1-R))$ this gives
\begin{equation}\label{pencil61}
 \omega=-d\log Z\wedge\frac{dk}{2L}
       =-d\log Z\wedge\frac{dv}{v^2+3}.
\end{equation}
Indeed $dx\wedge dy=t\,dt\wedge dk$, and
$\partial_t\log Z=-L/(t(L+Mt))$. Here $d\log z$ always means
$dz/z$. Set
\[
 \begin{array}{lll}
 A_1=(k-2)(k-1)^2,& A_2=k^2(1-2k),& A_3=1+k,\\
 B_1=(1-k)(2k-1),& B_2=k(1-k^2),& B_3=M .
 \end{array}
\]
For $C$ in this table let $H_C=C/B_1$ and $Y_C=1-H_C/Z$.
Substitution in the linear factors gives
\begin{equation}\label{units61}
 R=\prod_{i=1}^3 Y_{A_i}/Y_{B_i},\qquad
 x=Y_{B_1}/Y_{B_3},\qquad y=Y_{B_2}/Y_{B_3}.
\end{equation}

Write $\mathop{\rm Res}$ for the iterated residue at $x=0$ followed
by $y=0$, with the first differential placed first. It is legitimate
to use the parameters $T=Z-1$ followed by $k-1$. In fact, at fixed $x$,
$k-1=(y-x)/(x-1)$ has constant term $-y$ in $x$. The substitution
$y=1+k(x-1)$ leaves the iterated residue unchanged. To check this,
expand a monomial $x^a y^b\,dx\wedge dy$ in powers of $x$.
Only $b=-1$ contributes, since for $b\ne-1$ the form is exact.
For $b=-1$ the coefficient of $dk$ in $d\log y$ is
$1/(k-1-x/(1-x))$, whose residue at $k-1=0$ in that expansion is one.
Next $T=Lx/((x-1)B_1)$ is $x$ times a unit in
$\mathbb Z_p((k-1))[[x]]$. Ordinary change of uniformizer in the first
variable proves the assertion. The monomial check extends to Laurent
series here by truncating at the required $x$-degree, since every
coefficient so used involves only finitely many derivatives in $y$.
All denominators in \eqref{units61}, including each $Y_C$ if inverted,
are units of the iterated Laurent series ring. Indeed, $Y_{B_1}=T/(1+T)$
and for $C\ne B_1$ the constant in $T$ is a nonzero Laurent series
with unit leading coefficient, as the displayed polynomials show.

\subsubsection*{Primes greater than three}
Suppose $p>3$. In an unramified extension of $\mathbb Q_p$ let
$\eta,\bar\eta$ be the roots of $L$, with $\eta$ a primitive sixth root.
Put $\delta=\eta-\bar\eta$, $W=(k-\eta)/(k-\bar\eta)$ and
$\xi=W(1)$. Then $\delta^2=-3$, $\xi$ is a cube root of unity,
$W-\xi$ is a uniformizer at $k=1$, and
\[
 \omega=-\frac{1}{2\delta}\,\Omega,\qquad
 \Omega=d\log Z\wedge d\log W.
\]
Let $\mathcal O$ be the ring of integers of the extension and
$\sigma$ its Frobenius, so that $\sigma(\delta)=\ch\delta$.
Every $H_C$ is a product of integral powers of factors
$1-\lambda W$ with $\lambda^6=1$. Indeed, the zeros and poles in $k$
lie in $0,1,2,1/2,-1,\infty$. Substitution in $W$ gives the six
sixth roots of unity. Also, $C(\eta)=B_1(\eta)=M(\eta)$ for all
six entries, which fixes the value of $H_C$ at $W=0$ to be one.

All coefficient operations below take place in the $p$-adic completion
\[
 \mathcal A=\varprojlim_d (\mathcal O/p^d)((W-\xi))((Z-1)).
\]
Differentiation and residue extraction are continuous, and the residue
of an exact two-form is zero coefficientwise. Let $\varphi$ act by
$\sigma$ on coefficients and send $W,Z$ to $W^p,Z^p$. This is well
defined. The image of each local variable is its $p$th power plus $p$
times a polynomial with zero constant term. Modulo any $p^d$ the
inverse of that image is obtained by a finite geometric expansion.
For $g\in\mathcal A$,
\begin{equation}\label{trace61}
 \mathop{\rm Res}(\varphi(g)\Omega)
  =\sigma(\mathop{\rm Res}(g\Omega)).
\end{equation}
For details, in either variable write $V$ for the local variable,
$c$ for its centre and $P(V)=(V+c)^p-c^p$. The residue of
$P(V)^jP'(V)\,dV$ is zero unless $j=-1$, by exactness in characteristic
zero. For $j=-1$ it is $p$, since $P(V)/V^p$ belongs to $1+p\mathcal A$
and its logarithmic differential is exact. Thus pulling back a
two-form multiplies its residue by $p^2$ after applying $\sigma$.
The formula follows from $\varphi^*\Omega=p^2\Omega$. The
one-variable calculation extends termwise at each precision since
positive powers of $P$ have positive order and only finitely many
negative powers occur before substitution in each Laurent series.

\begin{lemma}\label{primitive61}
Let $G$ be any product of integral powers of the six $Y_C$. There is a
one-form $\gamma$ with coefficients in $p\mathcal A$ such that
\[
 \log\left(\frac{G^p}{\varphi(G)}\right)\Omega=d\gamma.
\]
\end{lemma}
\begin{proof}
All logarithms of ratios here converge, as their arguments are one
modulo $p$. First put
\[
 \Psi(U)=\log\left(\frac{(1-U)^p}{1-U^p}\right).
\]
For any $U$ used below, both $U$ and $1-U$ are units. There is a
function $J(U)\in p\mathcal A$ with
\begin{equation}\label{logprim61}
 dJ(U)=\Psi(U)\,d\log U .
\end{equation}
At the origin the logarithm and its proposed primitive have expansions
\[
 \Psi(U)=-p\sum_{p\nmid j,\ j\ge1}U^j/j,\qquad
 J(U)=-p\sum_{p\nmid j,\ j\ge1}U^j/j^2.
\]
To evaluate either series at a unit, reduce at precision $p^d$, replace
the periodic coefficients by a single block of length $p^d$ and divide
the resulting polynomial by $1-U^{p^d}$. This denominator is a unit
since $1-U$ is a unit. The reductions are compatible and give
\eqref{logprim61} also at such arguments. Indeed, the identities are
rational modulo $p^d$ with denominators invertible at zero, so equality
of expansions there gives equality after clearing denominators.
The same observation applies to the defining logarithm, whose series
in the difference from one truncates at each precision.

By additivity it suffices to treat $Y=1-U$, $U=H(W)/Z$ with $H=H_C$.
Write $U_0=\varphi(U)$,
$D=\log(H^p/\varphi(H))$ and $g(X)=X/(1-X)$.
The factorization of $H$ gives $D$ as an integral linear combination
of $\Psi(\lambda W)$ because $\sigma(\lambda)=\lambda^p$.
Consequently $D\,d\log W=dB$ for some $B\in p\mathcal A$.
For $\theta=X\,d/dX$ we have
\begin{align*}
 \log\left(\frac{Y^p}{\varphi(Y)}\right)
 &=\Psi(U)+\log\left(\frac{1-U_0\exp D}{1-U_0}\right)\\
 &=\Psi(U)-Dg(U_0)
   -\sum_{j\ge2}\frac{D^j}{j!}(\theta^{j-1}g)(U_0).
\end{align*}
The Taylor expansion follows by differentiation in $D$ and converges
since the iterates of $\theta$ applied to $g$ have integral coefficients
and only powers of $1-X$ as denominators.

The first term times $\Omega$ equals $-d(J(U)d\log W)$.
Put $\nu=p^{-1}d\log U_0$, an integral closed form since
$U_0=\sigma(H)(W^p)/Z^p$, where $\sigma(H)$ acts on coefficients.
Then $d\log W\wedge\nu=\Omega$ and $d g(U_0)\wedge\nu=0$,
so $Dg(U_0)\Omega=d(Bg(U_0)\nu)$.
Finally, a primitive of the negative of each displayed summand
with $j\ge2$, multiplied by $\Omega$, is
\[
 \frac{D^j}{p j!}(\theta^{j-2}g)(U_0)\,d\log W,
\]
since $d\log U_0\wedge d\log W=-p\Omega$. These coefficients
belong to $p\mathcal A$ and tend to zero because
$j-1-v_p(j!)\ge1$ for $j\ge2$. This proves the lemma.
\end{proof}

For every positive integer $N$, expansion of the exponential gives
\[
 G^{pN}-\varphi(G)^N
 \equiv N\varphi(G)^N\log(G^p/\varphi(G))\pmod{p^2N^2\mathcal A}.
\]
The residue of the right side times $\Omega$ is
$-N\mathop{\rm Res}(d(\varphi(G)^N)\wedge\gamma)$ by the lemma.
The differential here is divisible by $pN$ and $\gamma$ by $p$.
Thus, writing $I(G)=\mathop{\rm Res}(G\omega)$, we have proved
\begin{equation}\label{monomial61}
 I(G^{pN})\equiv\ch\sigma(I(G^N))\pmod{p^2N^2\mathcal O}
\end{equation}
by \eqref{trace61} and $\sigma(\delta)=\ch\delta$.

\subsubsection*{The ramified prime}
For $p=3$ we work directly in the $3$-adic completion of
$\mathbb Z_3((v-1))((Z-1))$. The variables $v-1=2(k-1)$ and $k-1$
differ by a unit. In view of \eqref{pencil61}, put
\[
 P(v)=-\sum_{q\ge0}\frac{(-3)^q}{2q+1}v^{-2q-1},\qquad
 dP=\frac{dv}{v^2+3},\qquad \omega=d(P\,d\log Z).
\]
This series converges integrally and $P(1)=P(-1)=0$, where the two
values are taken termwise. Indeed, for $\alpha^2=-3$ one has
\[
 -2\alpha P(1)=
 \log\left(\frac{1+\alpha}{1-\alpha}\right)=0,
\]
as $(1+\alpha)/(1-\alpha)=(-1+\alpha)/2$ is a cube root of unity.
The logarithm series converges in this ramified field and is additive
on products of elements congruent to one modulo its maximal ideal,
by the formal logarithm identity. The other value follows by oddness.

\begin{lemma}\label{three61}
For each of the six functions $H_C$ there is an integral $T_C$ in the
completed ring such that $dT_C=P\,d\log H_C$.
\end{lemma}
\begin{proof}
In terms of $v$ the six functions in their previous order are
\[
\begin{array}{lll}
 -\dfrac{(v-3)(v-1)}{4v}, &
 \dfrac{(v+1)^2}{2(v-1)}, &
 -\dfrac{v+3}{v(v-1)},\\[5pt]
 1, & \dfrac{(v+1)(v+3)}{4v}, &
 \dfrac{(v-3)(v+1)}{2v(v-1)} .
\end{array}
\]
It therefore suffices to treat $v-\epsilon$ for $\epsilon=\pm1$ and
$1-c/v$ for $c=\pm3$.

For the first pair use $P(\epsilon)=0$ and expand using
\[
 \frac{v^{-d}-\epsilon^{-d}}{v-\epsilon}
 =-\sum_{\ell=1}^{d}\epsilon^{-(d-\ell+1)}v^{-\ell},
 \qquad d=2q+1.
\]
The coefficient of $v^{-1}$ summed over $q$ is zero, again by
$P(\epsilon)=0$. For $2\le\ell\le 2q+1$, integration only costs
the additional denominator $\ell-1$. The resulting coefficients
are integral since
\[
 v_3(2q+1)+v_3(\ell-1)\le q.
\]
For $q=1,2,3,4$ the maxima on the left are $1,1,1,3$.
For $q\ge5$ use $(2q+1)2q<3^q$. The difference between the two
sides tends to infinity uniformly in $\ell$, so the primitives converge.

For the second pair write
\[
 d\log(1-c/v)=\sum_{j\ge1}c^j v^{-j-1}\,dv .
\]
After multiplication by $P$ the integration denominators give
$v_3(2q+1)+v_3(2q+1+j)\le q+j$. Indeed for $q+j=1,2,3,4$ the
maxima are $0,1,1,2$, respectively. For $q+j\ge5$ the product of
the two arguments is at most $4(q+j)^2<3^{q+j}$. This again gives
uniform convergence and integrality.
\end{proof}

For $G=\prod_C Y_C^{e_C}$ let $\beta=\sum_C e_C T_C\,d\log Y_C$.
Since $Y_C=1-H_C/Z$, we have
$d\log H_C\wedge d\log Y_C=d\log Z\wedge d\log Y_C$.
The lemma thus gives $d\beta=P\,d\log Z\wedge d\log G$.
Two integrations by parts now give
\begin{align*}
 I(G^N)
 &=-\mathop{\rm Res}(d(G^N)\wedge P\,d\log Z)
 =N\mathop{\rm Res}(G^N d\beta)\\
 &=-N^2\mathop{\rm Res}(G^N d\log G\wedge\beta)\in N^2\mathbb Z_3.
\end{align*}
Replacing $N$ by $3N$ gives the required divisibility since $\ch=0$
at this prime.

\begin{proof}[Proof of Proposition~\ref{strong61}]
Take $N=\gcd(n,i,j)$, $G_0=x^{-i/N}y^{-j/N}$ and
$G_1=G_0 R^{n/N}$. Both are products of the specified form by
\eqref{units61}. The finite geometric identity yields
\[
 s_n(i,j)=I(G_0^N)-I(G_1^N),\qquad
 s_{pn}(pi,pj)=I(G_0^{pN})-I(G_1^{pN}).
\]
Each individual residue is rational, as it can be taken in the original
variables. Subtracting \eqref{monomial61} for the two products gives
the result for $p>3$. The preceding divisibility gives it for $p=3$.
\end{proof}

\subsection{The reciprocal weight in Conjecture 61(ii)}\label{reciprocal61}
The same nodal parametrization gives a finite logarithm evaluation
with no condition on the splitting of $p$.
\begin{proposition}\label{first61ii}
For every odd prime $p$,
\[
 \sum_{k=1}^{p-1}\frac{(-1)^k F(k)}k\equiv-6q_p(2)\pmod p.
\]
\end{proposition}
\begin{proof}
Return to the coordinates $a,b,c$ of Proposition~\ref{nodal61}.
All coefficient calculations below work also at three since the
changes of variable have unit leading coefficient. The finite
logarithm identity gives
\[
 \operatorname{CT}\ell(R)
 \equiv \frac{1-\operatorname{CT}R^p-\operatorname{CT}f^p}{p}\pmod p .
\]
The constant term of $R^p$ is $8^p-1$ modulo $p^2$, since the
intermediate binomial coefficients occur cubed. Write
$f=Ab+B+C/b$ as above. Choose $z,z'$ with $z+z'=B$, $zz'=AC$.
Then
\[
 [b^0] f^p\equiv z^p+(z')^p\pmod{p^2}.
\]
Indeed factor $f=(z+Ab)(1+C/(zb))$. The constant term is
$\sum_{j=0}^p\binom pj^2 z^{p-j}(z')^j$ and the interior terms vanish.
In the parameter $a=4+t+3/t$ the two roots are
\[
 z=-2(t+2)^2/(t+1),\qquad
 z'=-2(2t+3)^2/(t(t+3)).
\]
We work at infinity, so the second power contributes $(-8)^p$
to the constant term in $a$. Set $u=t+1$. The first power is
$(-2)^p(u+1)^{2p}u^{-p}$. Extract the coefficient of $u^{-1}du$
after multiplication by
\[
 \frac{da}{a}=\left(\frac1u+\frac1{u+2}-\frac1{u-1}\right)du.
\]
This gives its constant term in $a$, by invariance of the residue
at infinity. The result divided by $(-2)^p$ is
\[
 \binom{2p}p+\sum_{j=1}^p\binom{2p}{p+j}\big((-2)^j-1\big).
\]
The first coefficient is $2$ modulo $p^2$ by expansion of
$2\prod_{i=1}^{p-1}(1+p/i)$. For $0<j<p$ use
$\binom{2p}{p-j}\equiv 2p(-1)^{j-1}/j\bmod p^2$, obtained by
extracting $2p/(p-j)$ and reducing the remaining binomial modulo
$p$. The interior sum is thus $2p(\ell(-1)-\ell(2))$, zero modulo
$p^2$ by the invariance of $\ell(X)$ under $X\mapsto1-X$ modulo $p$.
The last term is $-2^p-1$. Consequently
\[
 \operatorname{CT} f^p\equiv -8^p-2^p(1-2^p)\pmod{p^2}.
\]
Substitution gives $(2+2^p-4^p)/p\equiv-6q_p(2)\bmod p$,
as required.
\end{proof}

\subsection{The second harmonic moment in Conjecture 61}\label{sec:h261}
\begin{proposition}\label{h261}
For every prime $p>3$,
\[
 \sum_{k=0}^{p-1}(-1)^kF(k)\sum_{j=1}^k j^{-2}
 \equiv B_{p-2}(1/3)\pmod p ,
\]
where $B_m(x)$ denotes the Bernoulli polynomial.
\end{proposition}
\begin{proof}
Use the coordinates $a,b,t$, roots $\alpha,\beta$ and
$\delta=\omega-\omega^2$ of Lemma~\ref{finite61}. All finite
polylogarithms below are over $\Fp(\omega)$. Write
\[
 D_2(x)=\sum_{i=1}^{p-1}x^i/i^2,\qquad
 D_2(X,Y)=\sum_{i=1}^{p-1}X^iY^{p-i}/i^2.
\]
Thus $D_2(X,Y)=D_2(Y,X)$, and $D_2(1)=0$. Summation of the geometric
progression shows that the desired sum is the constant term in $a$ of
\[
 H(a)=[b^0]\frac{D_2(R)}{1-R}.
\]
This quotient is a polynomial in $R$ of degree at most $p-2$.

\smallskip
\noindent\emph{Reduction to logarithms.}
Factor
\[
 1-R=A(b-r)(b-s)/b,\qquad R=-A(b-\lambda)(b-\mu)/b,
\]
where $A=4a-2$, $a=4+t+3/t$, and
\[
 r=\frac{t(t+2)}{(t+1)(2t+3)},\quad
 s=\frac{2t+3}{(t+2)(t+3)},\quad
 \lambda=\frac12,\quad \mu=\frac2a .
\]
Put $Y=A(r-s)H$. Since
$A(r-s)=2(t^2+3t+3)(t^2-3)/(t(t+1)(t+3))$, we have
\[
 H(a)\frac{da}{a}=\frac{Y\,dt}{2(t-\alpha)(t-\beta)}.
\]
If $Y_+$ denotes the strictly positive powers at infinity, the answer is
$(Y_+(\alpha)-Y_+(\beta))/(2\delta)$. The degree of $Y_+$ is at most
$p-1$, so the polynomial part of $Y'$ determines it.

Write $P(b)$ for the negative part of $\ell(R)$ as a Laurent polynomial
in $b$. We claim
\begin{equation}\label{dYh261}
 dY=\sum_{\nu=\lambda,\mu}P(\nu)\,d\log
 \frac{(\nu-r)s}{(\nu-s)r}.
\end{equation}
In fact $Y$ is the residue at $b=0$ of
$D_2(R)d_b\log((b-r)/(b-s))$. Differentiate with respect to $t$
and integrate by parts in $b$, using $dD_2(R)=\ell(R)d\log R$.
The resulting coefficient of $\ell(R)$ is the coefficient of
$dt\wedge db$ in $d\log R\wedge d\log((b-r)/(b-s))$.
It has no poles at $r,s$, where $R$ is identically one on the
respective sections. As a function of $b$ it tends to zero at infinity.
Its simple pole coefficients at $\nu=\lambda,\mu$ and at zero,
multiplied by $dt$, are $-d\log((\nu-r)/(\nu-s))$ and $d\log(r/s)$.
The residue of $\ell(R)\,db/(b-\nu)$ at zero is $-P(\nu)$.
Also $[b^0]\ell(R)=-P(\lambda)-P(\mu)$ by the symmetry
$b\mapsto\lambda\mu/b$ and $\ell(R(\lambda))=0$. This proves
\eqref{dYh261}.

For the following two small tables let $e_{\nu b}$ be the order
at $t=b$ of the argument of the logarithm in \eqref{dYh261}.
Define $m_{\nu c}$ by the second table.
\[
\begin{array}{c|rrrrr}
 b&0&-1&-2&-3&-3/2\\\hline
 e_{\lambda b}&-2&-1&-1&1&1\\
 e_{\mu b}&1&2&-1&-2&1
\end{array}
\qquad
\begin{array}{c|rrrrr}
 c&-1&-2&-3/2&\delta&-\delta\\\hline
 m_{\lambda c}&2&-1&0&-1&-1\\
 m_{\mu c}&-1&0&1&1&1
\end{array}
\]
We have at infinity
\[
 P(\nu)=-2t^p\sum_c m_{\nu c}\ell(c/t)+O(1).
\]
Here are details of the expansion. The negative powers in
$(1-R^p-(1-R)^p)/p$ give
\[
 P(\nu)=(Ars/\nu)^p
 \big(\ell(\nu/r)+\ell(\nu/s)-\ell(\nu/\lambda)-\ell(\nu/\mu)\big).
\]
Indeed write $1-R=(Ars/b)(1-b/r)(1-b/s)$ and use the analogous
factorization of $R$ at zero, retaining powers below $p$ in the two
products before multiplying by $b^{-p}$.
Set $h=Ars/\nu$, $g=A\nu$, $z=-Ar$, $w=-As$. Using characteristic
zero lifts of the rational functions before division, the last display is
\[
 \frac{h^p+g^p+z^p+w^p-(h+z)^p-(h+w)^p+(h-g)^p}{p}\pmod p .
\]
For a rational function $U$ of degree one at infinity with leading
coefficient $u$, write $L(U)=\sum_c\operatorname{ord}_c(U)\ell(c/t)$
over its finite zeros and poles. Then
$U^p=u^pt^p(1-pL(U))+O(1)\bmod p^2$ by expanding the linear factors.
Bounded terms before taking the $p$th power stay bounded.
Here $z=-2(t+2)^2/(t+1)$, $w=-2(2t+3)^2/(t(t+3))$.
For $\nu=\lambda$, $g=(t+2)(2t+3)/t$,
$h=4(t+2)(2t+3)/((t+1)(t+3))$, and the two swap for $\nu=\mu$.
The leading powers cancel in pairs. For the first row the logarithmic
combination is $-L(z)+L(g)+L(h+z)-L(h-g)$, and for the
second it is $-L(z)+L(h)-L(h+w)+L(h-g)$, using the swapped values.
Factoring gives precisely the second table.

\smallskip
\noindent\emph{Integration.}
Define
\[
 J(X,Y,Z)=\sum_{\substack{i,j\ge1\\i+j\le p}}
 \frac{X^iY^j Z^{p-i-j}}{ij}
 =D_2(Z-X,Z-Y)-D_2(Z-X,Z)-D_2(Z,Z-Y).
\]
For the identity differentiate both sides in $X$. Summing a geometric
series gives
$(Z^p\ell(Y/Z)-X^p\ell(Y/X))/(Z-X)$ on the left.
The binomial formula for $\ell$ gives the same expression on the
right. Both sides have $X$-degree below $p$ and vanish at $X=0$.
The polynomial part at infinity of $t^p\ell(c/t)/(t-b)$
integrated with zero constant is $J(c,t,b)$ by direct expansion.
It follows from \eqref{dYh261} that the answer is $-V/\delta$, where
\begin{align*}
 V&=\sum_{\nu,b,c}e_{\nu b}m_{\nu c}
   \big(K(b,c,\alpha)-K(b,c,\beta)\big),\\
 K(b,c,y)&=D_2(b-c,b-y)-D_2(b,b-y).
\end{align*}

\smallskip
\noindent\emph{Finite dilogarithm calculation.}
We give the reduction explicitly. For brevity, in the algebraic
coefficients of the next computations the notation $[u]$ means $u^p$.
The following identities are useful:
\begin{align*}
 D_2(x)&=[x]D_2(1/x),\\
 [x]D_2(x)+[1-x]D_2(1-x)&=-\ell(x)^2/2,\\
 D_2(x^2)&=2[1+x]D_2(x)+2[1-x]D_2(-x).
\end{align*}
The first and last follow by reversing or separating indices.
For the middle one differentiate and use $\ell(1-x)=\ell(x)$ and
$\ell'(x)=(1-x)^{p-1}-x^{p-1}$. The difference is a polynomial in
$x^p$ of degree at most one in $x^p$ and vanishes at zero and one.

One further identity is needed. Put $u=1-x$, $v=1-\omega x$,
$h_0=\ell(\omega)$. Then
\begin{align*}
 &-D_2(x)+[1-\omega]D_2(u)+D_2(\omega x)
   -[u]D_2(1-v/u)\\
 &\quad+[v]\big(D_2(\omega u/v)-D_2(1-\omega u/v)\big)
     +h_0\ell(x)=D_2(\omega)-[u]D_2(1-\omega).
\end{align*}
Indeed both sides are polynomials of degree at most $p$.
For differentiation use
\[
 [u]\ell(v/u)=\ell(\omega x)-\ell(x)-[x]h_0,\qquad
 [v]\ell(\omega u/v)=-\ell(\omega x)+[\omega]\ell(x)+h_0
\]
from the binomial formula. The derivative of the left side cancels,
using $d\ell(x)=-[x]\,d\log x-[u]\,d\log u$.
Evaluation at $x=0,1$ proves the formula.

For transparency we record the coefficient arithmetic. In the next
three displays \emph{all} algebraic multipliers outside $D_2$ and
$q_i=q_p(i)$ stand for their Frobenius images. Put $d=\delta$ and
$E_x=D_2(x)$. Reduction by inversion and the middle identity above gives
\begin{align*}
 V={}&(3+d)E_\omega/2+(9-9d)E_{-\omega}/2\\
 &+(6-3d)E_d-(6+3d)E_{-d}-3dE_{-2}+3dE_2\\
 &+6d q_2^2-9d q_2q_3+3d q_3^2/2 .
\end{align*}
For explicit instructions to reproduce this reduction, replace
each $D_2(X,Y)$ by $Y^p E_{X/Y}$ and group equal arguments before
reducing. Start with the representatives
$\omega,-\omega,d,-d,-2,2,-3$.
For each current argument $x$, obtain $E_{1/x}$ by inversion,
then $E_{1-1/x}$ by the middle identity, repeating this operation
three times. Use $E_0=E_1=0$. In this calculation
$\ell(x)=-[x]q(x)-[1-x]q(1-x)$ with
$q(x)=(v_2(Nx)q_2+v_3(Nx)q_3)/2$,
where $N$ is the norm from $\mathbb Q(\omega)$.
Indeed each nonzero argument and complement here is a product of a
sixth root of unity and powers of $2,d$, as follows by factoring
in the displayed list. Thus $x^p/[x]$ with the denominator lifted
by the automorphism $\omega\mapsto\omega^p$ equals $1+pq(x)\bmod p^2$,
using $d^2=-3$. The formula for $\ell$ follows by subtraction.
All divisions in this computation have denominators supported at
two and three.

Apply duplication at $1/2,d,\omega$ successively, using $E_2=-q_2^2$
from the middle identity at $2$. Eliminating $E_{-2},E_{-3},E_{-\omega}$
gives
\[
 V=-\frac{21+7d}{4}E_\omega-\frac{3+3d}{4}E_d+
 \frac{3-3d}{4}E_{-d}-\frac{3d}{16}q_3^2.
\]
The further identity at $x=-1$, reduced in exactly the same way, gives
\[
 0=-\frac{5d}{6}E_\omega+\frac{d-1}{4}E_d
    -\frac12E_{-d}+\frac{d-3}{32}q_3^2.
\]
Subtracting $3(d-1)/2$ times this zero from the preceding expression
gives $V=(-9-3d)E_\omega$ in the same convention, that is,
$V=6\delta^p\omega^pD_2(\omega)$.

Finally $D_2(\omega)+D_2(\omega^2)=
\frac13\sum_{j=1}^{\lfloor p/3\rfloor}j^{-2}
=\chi B_{p-2}(1/3)/6$ by the Bernoulli polynomial difference formula
and reflection, where $\chi=\ch$.
Inversion therefore gives
\[
 D_2(\omega)=-\chi\omega^{2p}B_{p-2}(1/3)/6.
\]
As $\delta^p=\chi\delta$, this proves $-V/\delta=B_{p-2}(1/3)$.
\end{proof}

\subsection{A one-variable test for the third prime digit}\label{next61}
Let $p>3$, $\chi=\ch$, $h=k-1$, $L=1+h+h^2$ and
$H=\sum_{j=1}^{\lfloor p/3\rfloor}j^{-2}$ in $\Fp$. We now reuse $h$ as a variable. Retain the pencil
and order its six entries as $A_1,A_2,A_3,B_1,B_2,B_3$, numbering them
from zero. Write $r_i=H_C$ in this order and $e_i=1,1,1,-1,-1,-1$,
respectively. For $q$ regular at $h=0$ put
\[
 \mathcal D(q)=[h^{p-1}]\frac{1}{L}\sum_{a=1}^{p-1}\frac{q^a}{a^2}.
\]
Use the following oriented pairs and weights:
\[
\begin{array}{c|rrrrrrrr}
 ij&01&02&03&04&05&12&31&41\\\hline
 a_{ij}&-2&-2&-2&4&2&0&4&-2\\
 ij&15&32&42&25&34&35&45\\\hline
 a_{ij}&0&4&-2&0&-12&-4&2
\end{array}
\]
\begin{proposition}\label{dilog61}
Writing $s_p=s_p(0,0)$, one has
\[
 \frac{s_p-\chi}{p^2}
 \equiv -\frac12\sum_{ij}a_{ij}\mathcal D(r_i/r_j)-\frac32\chi H
 \pmod p.
\]
Consequently the prime formula with correction
$-p^2 B_{p-2}(1/3)/12$ is equivalent to the single identity
$\sum a_{ij}\mathcal D(r_i/r_j)=-8\chi H/3$.
\end{proposition}
\begin{proof}
Use the notation of Lemma~\ref{primitive61}. Write $g_i=g(r_i/Z)$,
$P(U)=\Psi(U)/p$, $J_0(U)=J(U)/p$,
$D_i=p^{-1}\log(r_i^p/\varphi(r_i))$, and take $dB_i'=D_i\,d\log W$
with $B_i'$ the corresponding linear combination of $J_0(\lambda W)$.
Write $\lambda_0=p^{-1}d\log\varphi(R)=-\sum e_i g_i^p\nu_i\bmod p$
where $\nu_i=p^{-1}d\log\varphi(r_i/Z)$.
The logarithm $P_R=p^{-1}\log(R^p/\varphi(R))$ is congruent to
$\sum e_i(P(r_i/Z)-D_i g_i^p)$ modulo $p$.
The proof of that lemma gives $P_R\Omega=d\gamma_0$ with
\[
 \gamma_0\equiv\sum_i e_i\left(
 (-J_0(r_i/Z)+D_i^2g_i^p/2)d\log W-B_i'g_i^p\nu_i\right)\pmod p .
\]
The terms of index $j\ge3$ in the primitive vanish since
$j-2-v_p(j!)>0$. As $I(1)=0$ by the pencil and $s_1=1$,
the trace formula, the exponential expansion through order two and
integration by parts give
\[
 \frac{s_p-\chi}{p^2}\equiv\frac1{2\delta}
 \mathop{\rm Res} R^p\left(P_R^2\Omega/2-\lambda_0\wedge\gamma_0\right)
 \pmod p.
\]

Modulo $p$ the functions $P(U)$ and $J_0(U)$ are respectively
$-\sum_{a=1}^{p-1}U^a/a$ and $-\ell_2(U)$ divided by $1-U^p$,
where $\ell_2(X)=\sum_{a=1}^{p-1}X^a/a^2$.
Against a $p$th power times $d\log Z$ only exponents divisible by
$p$ contribute, since $Z^j\,d\log Z$ is exact otherwise.
Thus single $P(r_i/Z)$ and $J_0(r_i/Z)$ terms disappear.
Likewise the $B_i'$ terms disappear in $W$, since the coefficients
of $\nu_i$ in logarithmic coordinates reduce to $p$th powers.
In a product of two $P$ terms the two exponents must add to $p$,
giving $-g_j^p(1+g_i^p)\ell_2(r_i/r_j)$.
The remaining squares combine by symmetry into
$-g_i^p g_j^p(D_i-D_j)^2/2$ per unordered pair.
Define
\[
 A_{ij}'=e_ie_j\mathop{\rm Res}_{Z=1}R g_j(1+g_i)d\log Z,\qquad
 B_{ij}'=e_ie_j\mathop{\rm Res}_{Z=1}R g_jg_i d\log Z .
\]
Since $d\log W=\delta\,dh/L$, the result to evaluate is
\[
 -\frac12\sum_{ij}\mathop{\rm Res}_{h=0}
 \left((A_{ij}')^p\ell_2(r_i/r_j)
              +(B_{ij}')^p(D_i-D_j)^2/2\right)\frac{dh}{L}.
\]
Both rational coefficients have at most a simple pole at $h=0$,
and the residue of $A_{ij}'dh$ is $a_{ij}$ in the table.
Thus the first part is as claimed.

For clarity we give the calculation of the squares. Put
$\zeta=\eta$ and $b_l=g(\zeta^l W)$ for $0\le l<6$.
For each pair let $n_l$ be the order of $r_i/r_j$ at
$k=\infty,2,1,1/2,0,-1$ respectively. Then
$D_i-D_j=\sum n_lP(\zeta^lW)$, since the factors are normalized
to one at $W=0$. Pairing powers as before gives for the square
$-2\sum_{l<m}n_ln_m\ell_2(\zeta^{l-m})b_m^p(1+b_l^p)$
under the residue. Put
\[
 E_j=\frac1{36}\sum_{a=0}^5 c_a\zeta^{aj},\qquad
 (c_0,\ldots,c_5)=(5,5,-4,-1,-1,-4).
\]
Then $\ell_2(\zeta^j)=H\sigma(E_j)$. Indeed the sum of inverse
squares up to $(p-1)/2$ vanishes. Splitting $H$ into even and
odd indices and reflecting the latter gives
$\sum_{i\le p/6}i^{-2}=5H$. Thus classes $0,3$ modulo six
contribute $5H/36,-H/36$. Reflection $a\mapsto p-a$
and the vanishing total give the remaining classes.
The trace rule in $W$ now gives the second contribution as
$\chi H/2$ times the sum over pairs of
\[
 \sum_{l<m}n_ln_m E_{l-m}\mathop{\rm Res}_{h=0}
 B_{ij}' b_m(1+b_l)\,dh/L .
\]
In table order these rational numbers multiplied by nine are
\[
 -20,2,0,10,0,5,21,-12,10,5,0,-8,-32,0,-8 .
\]
They sum to $-27$. To reproduce both tables expand $R$ at $Z=1$
as $(2L/h)((Z-1)^{-1}+\sum_{i\ne3}e_i/(1-r_i)+O(Z-1))$.
Use $g_3=(Z-1)^{-1}$ and the value $r_i/(1-r_i)$ and derivative
$-r_i/(1-r_i)^2$ for the other factors. In the last residue insert
$b_l=\zeta^l(h+1-\zeta)/(h+\zeta-\zeta^l(h+1-\zeta))$.
These operations are also implemented in \texttt{dilog61.py}.
Finally the power sum formula gives
$H=\chi B_{p-2}(1/3)/2$ in $\Fp$ by reflection of the Bernoulli
polynomial and $B_{p-2}=0$. This proves the equivalence.
\end{proof}

\subsection{Evaluation of the one-variable test}\label{finishD}
\begin{proposition}\label{p361}
For every prime $p>3$,
\[
 s_p\equiv\ch-\frac{p^2}{12} B_{p-2}(1/3)\pmod{p^3}.
\]
\end{proposition}
\begin{proof}
Use $d=\delta$, $\omega=(d-1)/2$, taking $\eta=(1+d)/2$ in
the pencil. Thus $d^2=-3$. Here $\omega$ denotes the cube root
of unity used in Proposition~\ref{h261}. Directly, for $p=5,7$
the pairs $(s_p\bmod p^3,H\bmod p)$ are $(24,1),(148,3)$,
which give the claim. Assume $p>7$.

\paragraph{Evaluating a truncated series.}
Write $q=r_i/r_j$ for one of the terms with $a_{ij}\ne0$.
In this paragraph $q$ denotes a function. Let $P$ be the Taylor
polynomial of $D_2(q(h))$ through degree $p-1$ at zero.
With $\epsilon_\omega=-1,\ \epsilon_{\omega^2}=1$, partial
fractions of $1/L$ give
\[
 d\mathcal D(q)=\sum_{\lambda=\omega,\omega^2}
       \epsilon_\lambda\lambda^{-p}P(\lambda).
\]
Write $z=q(0)$, $n_b=\operatorname{ord}_b q$ and
$m_b=\operatorname{ord}_b(1-q)$ for finite $b$. In these pairs
$z=0$ except for $34$, where $z=1/2$. Put
$w_c=z^p n_c+(1-z)^p m_c$ for $c\ne0$.
For the polynomial $J$ of Section~\ref{sec:h261} define
\[
 K_\lambda(b,c)=D_2(\lambda/c)+
 \begin{cases}
  (\lambda/b)^p J(b/c,b/\lambda,1)&b\ne0,\\
  0&b=0 .
 \end{cases}
\]
Then
\begin{equation}\label{evalTaylor61}
 P(\lambda)=D_2(z)-\ell(z)\sum_{b\ne0}n_b\ell(\lambda/b)
           +\sum_b\sum_{c\ne0}n_b w_c K_\lambda(b,c),
\end{equation}
where $b=0$ is allowed in the double sum.

To see this, use
$d\ell(q)=-q^p d\log q-(1-q)^p d\log(1-q)$.
Through degree $p-1$ this gives
$\ell(q)=\ell(z)+\sum_{c\ne0}w_c\ell(h/c)$.
When $z=0$ the pole at zero in $d\log q$ multiplies $q^p$
of order at least $p$, so it has no effect through degree $p-2$
of the differential. Integrate $\ell(q)d\log q$ through that
degree. The term with $b=0$ integrates to $D_2(\lambda/c)$.
For $b\ne0$ the cross term is
\[
 -\sum_{i,j\ge1,\ i+j<p}
 \frac{(\lambda/c)^i(\lambda/b)^j}{i(i+j)} .
\]
Set $v=p-i-j$. The new sum is
$(\lambda/b)^p\sum_{i,v\ge1,\ i+v<p}(b/c)^i(b/\lambda)^v/(iv)$.
Restoring the boundary $i+v=p$ gives exactly $K_\lambda(b,c)$.
This proves \eqref{evalTaylor61}.

\paragraph{A certificate over the quadratic field.}
As in Section~\ref{sec:h261}, multipliers in the following algebraic
reduction denote their Frobenius images. Write $E_x=D_2(x)$ and
\[
 \mathcal U=d\sum_{ij}a_{ij}\mathcal D(r_i/r_j)
\]
where this defining $d$ is literal, before applying the convention.
In other words form $\mathcal U$ by summing the right side of
\eqref{evalTaylor61} with multipliers $a_{ij}\epsilon_\lambda/\lambda$
in the convention just specified. Put
\[
 A=E_{\omega^2}-2(1+\omega)E_\omega-2(1-\omega)E_{-\omega},
 \qquad C=E_2+q_p(2)^2 .
\]
Both are zero by duplication and reflection. For $u=1-x$, $v=1-yx$
write
\begin{align*}
 J_{x,y}={}&-E_x+(1-y)E_u+E_{yx}-uE_{1-v/u}\\
 &+v(E_{yu/v}-E_{1-yu/v})+\ell(x)\ell(y)-E_y+uE_{1-y}.
\end{align*}
This is zero by the further identity of Section~\ref{sec:h261}.
Its proof there uses only the two finite logarithm relations,
which hold with any fixed $y$ in place of $\omega$ by the very
same binomial expansions. In particular this use does not require
$y$ to be a root of unity.

The coefficient identity we use is
\begin{align*}
 \mathcal U-8d\omega E_\omega
 ={}&(-4+4d/3)A+(-16+34d)C+\sum_{x,y}c_{x,y}J_{x,y},\\
 &\begin{array}{rr|r}
 x&y&c_{x,y}\\\hline
 -1&\omega&8-8d\\
 -1&1+d&1-d\\
 -1&1-d&-1-d\\
 -1&(3+d)/6&(-3-d)/2\\
 -1&(3-d)/6&(3-d)/2\\
 -d&(1-d)/2&(5-d)/2\\
 -d/3&(1-d)/2&(9-d)/2
 \end{array}
\end{align*}
Here are full verification instructions for this small algebraic
certificate. First expand $J$ by its three homogeneous $D_2$ terms,
using $D_2(X,Y)=Y^p E_{X/Y}$ for $Y\ne0$ and zero at $Y=0$.
Collect the resulting arguments. For the first seven representatives
in Section~\ref{sec:h261} use the same inversion and reflection
procedure, retaining the three quadratic monomials in $q_p(2),q_p(3)$.
For each of the following ten further representatives retain two
formal entries $E_x,\ell(x)^2$:
\[
 -1\pm d,\quad (-3\pm d)/6,\quad
 \pm 2d/3,\quad (3\pm d)/12,\quad 2\pm 2d/3 .
\]
Generate the six values in each orbit by the following rule. At the
current $x$ put $y=1/x$. Assign $E_y=y E_x$,
$\ell(y)^2=y^2\ell(x)^2$, then set
\[
 E_{1-y}=\frac{-\ell(y)^2/2-y E_y}{1-y},
 \qquad\ell(1-y)^2=\ell(y)^2 .
\]
Repeat at $1-y$ three steps in total. The rule for the squared
logarithm follows by reversing indices in $\ell$. Take
$E_0=E_1=0$ and keep the first assignment in case of repetition.
All products of two logarithms outside these additional orbits use
the norm formula of Section~\ref{sec:h261}. On subtracting the right
side from the left all $7+3+20$ coefficients vanish, reducing
$d^2$ to $-3$ after multiplication. This calculation over
$\mathbb Q(d)$ is implemented in \texttt{third\_digit.py}.
All divisions reduce at $p>7$: the finite nonzero zeros and poles
in the Taylor calculation and the additional orbit divisions have
norms supported at $2,3,7$. No logarithm of an additional algebraic generator enters the coefficient comparison.

Returning to literal notation gives
$\mathcal U=8d^p\omega^p D_2(\omega)$. By the last step of
Proposition~\ref{h261}, $D_2(\omega)=-\omega^{2p} H/3$.
Hence the sum in Proposition~\ref{dilog61} equals
$-8\chi H/3$, proving the prime formula.
\end{proof}

\section{The Catalan sum}\label{catalan}
Let $w_{ab}=\binom ab^2B_b$, $g_a=\sum_b w_{ab}$, and
$R_a=\sum_b(a-b)^2w_{ab}$, with each sum over $0\le b\le a$.
\begin{lemma}\label{moments}
One has
\[
 \sum_b b w_{ab}=\frac{2a}3g_a,\quad
 R_a=a^2 g_{a-1},\quad
 \sum_b b^2 w_{ab}=R_a+\frac{a^2}3g_a ,
\]
where $R_0=0$. Moreover $6G(a)=5g_{a+1}-9g_a$.
\end{lemma}
\begin{proof}
By Vandermonde, $g_a$ is the sum of
$\binom a{u,v,w}^2$ over $u+v+w=a$ with nonnegative entries. Fixing $u+v=b$ gives $w_{ab}$. Symmetry proves the first identity. Using $(a-b)\binom ab=a\binom{a-1}b$ proves the second, and expansion gives the third.
For the remaining formula, $g_a$ is the constant coefficient of
$[(X+Y+Z)(X^{-1}+Y^{-1}+Z^{-1})]^a$. Multiplying by one more copy gives three diagonal terms $g_a$ and six equal contributions from ratios of distinct variables. For one ratio, fixing the total $b$ on the two selected variables gives
$\sum_b\binom ab^2\binom{2b}{b-1}$ by Vandermonde. Since $\binom{2b}{b-1}=B_b b/(b+1)$,
\[
 g_{a+1}=3g_a+6\sum_b\frac{b}{b+1}w_{ab}.
\]
Substitution gives the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C}, last row]
For each fixed $0\le i<p$ the sequence $a\mapsto g_{pa+i}$ lies modulo $p^3$ in the span over $\Zp$ of
\begin{equation}\label{basis}
 g_a,\quad ag_a,\quad a^2g_a,\quad R_a .
\end{equation}
Indeed expand each summand with index $pb+j$ using Lemma~\ref{factor}. For the central binomial factor one has the exact equality
\[
 B_{pb+j}=B_{pb}B_j\,
 \frac{\prod_{s=1}^{2j}(1+2pb/s)}{\prod_{s=1}^{j}(1+pb/s)^2}.
\]
When $2j\ge p$ remove $s=p$ first, producing $1+2b$. In that case $p\mid B_j$, so the remaining product needs only its constant and linear terms in $pb$. Thus for $j\le i$ the product of the three binomial coefficients is $w_{ab}$ times a polynomial of total degree at most two in $a,b$ modulo $p^3$. For $j>i$ the squared binomial already supplies $p^2(a-b)^2$ times $\binom ab^2$ and a constant, so we can discard $j>h$ and replace the central factor by $B_b B_j$ otherwise. The moment identities prove the assertion. In particular for $i=0$ only the latter terms and $j=0$ occur, so for a constant $\gamma$ independent of $a$,
\[
 g_{pa}-g_a\equiv p^2\gamma R_a\pmod{p^3}.
\]
Applying Lemma~\ref{moments} to consecutive discrepancies yields
\[
 6(D(a+1)-D(a))=
 5(g_{p(a+1)}-g_{a+1}-g_{pa}+g_a)
 -4\left(\sum_{i=0}^{p-1}g_{pa+i}-g_a\right).
\]
Since $R_{a+1}=(a+1)^2g_a$, this belongs to the same span. At $a=0,1,2,3$ the matrix of \eqref{basis} is
\[
 \begin{pmatrix}
 1&0&0&0\\3&3&3&1\\15&30&60&12\\93&279&837&135
 \end{pmatrix}
\]
with determinant $432$, a unit. This proves the four-test criterion as before.

To prove unconditional divisibility by $p^2$, use the symmetric multinomial expression directly. A carry from the last digits makes the multinomial divisible by $p$, hence gives zero after squaring. Without a carry write the three indices as $pA+r,pB+s,pC+t$, where $A+B+C=a$ and $r+s+t=i$. By the factorial argument of Lemma~\ref{factor}, the squared multinomial is congruent modulo $p^2$ to
\[
 \binom a{A,B,C}^2\binom i{r,s,t}^2
 \bigl(1+2p(aH_i-AH_r-BH_s-CH_t)\bigr).
\]
By symmetry each high index has weighted sum $ag_a/3$. Each low index has the same harmonic sum, which for $t=i-j$ is $\sum_{j\le i}w_{ij}H_{i-j}$. It follows that
\[
 g_{pa+i}\equiv g_ag_i+2pa g_a E_i\pmod{p^2},\qquad
 E_i=\sum_{j=0}^i w_{ij}(H_i-H_{i-j}).
\]
For $j>h$ the summands vanish modulo $p$. For $j\le h$, twice the remaining inner expression without $B_j$ is the derivative of $\binom Xj^2$ at $X=i$. For $i<j$ that derivative vanishes as well. Its degree is at most $2j-1<p-1$ for $j>0$, and it is zero for $j=0$. Summing a polynomial of degree below $p-1$ over $\Fp$ gives zero. Therefore $\sum_{i<p}E_i\equiv0\bmod p$. Sun's congruence \cite[Theorem 1.1(i), (1.5)]{gn} gives $\sum_{i<p}g_i\equiv1\bmod p^2$. Hence $\sum_{i<p}g_{pa+i}\equiv g_a\bmod p^2$. Together with the endpoint formula this proves the last assertion.
\end{proof}

\subsection{The cubic normalization of the Catalan sum}\label{cubic61}

We next recover the full multiplier factor $n^3$ in
the last row of Theorem~\ref{C}. The method uses a change of variables
in which every divisor is defined by a binomial. In the last step the
two terms of the weight cancel sums over thirds of a period.

\begin{proposition}\label{strongG}
For every prime $p>3$ and integer $n\ge1$ one has
\[
 \sum_{k=n}^{pn-1} G(k)\in p^3n^3\Zp.
\]
This is the first congruence of \cite[(4.12)]{list}.
\end{proposition}

\subsubsection*{The coordinates and the residue}
In this subsection put
\[
 R=(1+x+y)(1+x^{-1}+y^{-1}),\quad
 \Omega=\left(5-\frac{4}{R-1}\right)d\log x\wedge d\log y,\quad
 V=\frac{x+y}{y(1+x)}.
\]
Since $g_k=\operatorname{CT} R^k$, Lemma~\ref{moments} gives
\begin{equation}\label{resG}
 6\sum_{k=n}^{pn-1}G(k)
 =\mathop{\rm Res}\big((R^{pn}-R^n)\Omega\big).
\end{equation}
The residue at $x=0$ followed by $y=0$ can also be taken at $V=1$
followed by $y=0$, since $V-1=x(1-y)/(y(1+x))$. Factoring
$R-1=(x+y)(1+x)(1+y)/(xy)$ gives
\begin{align*}
 R&=\frac{(1-V/y)(1-Vy^2)}{(1-V)(1-Vy)},\\
 \Omega&=5\big(d\log(1-V)-d\log(1-Vy)\big)\wedge d\log y
       -4\,d\log V\wedge\frac{dy}{1-y^2}.
\end{align*}

Write $B=d\log V\wedge d\log y$. For an exponent vector
$b=(b_1,b_2)$ also denote by $b$ the one-form
$b_1d\log V+b_2d\log y$, so $b\wedge b'=\det(b,b')B$.
Use the six indices of the following table, in the order displayed.
\[
\begin{array}{c|rrrrrr}
 i&-1&0&1&2&+&-\\ \hline
 U_i&V/y&V&Vy&Vy^2&y&-y\\
 c_i&1&-1&-1&1&0&0\\
 \tau_i&0&(0,5)&(0,-5)&0&(-2,0)&(2,0)
\end{array}
\]
Put $b_i=d\log U_i$, $D_{ij}=\det(b_i,b_j)$ and
$l_i=d\log(1-U_i)$. Then
\[
 R=\prod_i (1-U_i)^{c_i},\quad
 d\log R=\sum_i c_i l_i,\quad \Omega=\sum_i l_i\wedge\tau_i.
\]

All rational functions are taken in the $p$-adic completion $\mathcal L$
of the ring
\[
 \Zp[V^{\pm1},y^{\pm1},(1-U_i)^{-1}\colon i=-1,0,1,2,+,-].
\]
They have well-defined expansions both in $\Zp((y))((V-1))$ and in
$\Zp((y))((V))$, with $p$-adic completion understood on both sides.
After reduction modulo any $p^d$ both expansion maps are injective,
by clearing the denominators. The first expansion is used for residues
and the second for checking divisibility of coefficients.
Let $\varphi$ send $V,y$ to $V^p,y^p$, respectively. Then
$\varphi(U_i)=U_i^p$. Its pullback on two-forms multiplies the residue
by $p^2$, by the argument for \eqref{trace61}, now with second centre
zero. In particular $\varphi^*\Omega/p^2$ has integral coefficients.

\subsubsection*{Two integrations by parts}
Use the functions $\Psi,J$ of \eqref{logprim61} and put
\[
 P_i=\Psi(U_i)/p,\qquad J_i=J(U_i)/p,\qquad
 P=\sum_i c_iP_i,\qquad \beta=\sum_i P_i\tau_i.
\]
They are integral in the completed ring, by the periodic-series argument
given there. In particular $dJ_i=P_i b_i$. For a parameter $t$ define
\begin{align*}
 l_i(t)&=l_i-t\,dP_i,\qquad \lambda(t)=\sum_i c_i l_i(t),\\
 \Omega(t)&=\sum_i l_i(t)\wedge\tau_i,\qquad
 T(t)=R^{pn}\exp(-pn\,tP).
\end{align*}
The differential $d$ concerns $V,y$ only. Thus $dT(t)=pnT(t)\lambda(t)$,
$\partial_t\Omega(t)=-d\beta$, and $T(1)=\varphi(R)^n$,
$\Omega(1)=\varphi^*\Omega/p^2$.

Set $Q=pn$. Integrating the negative of $\partial_t(T(t)\Omega(t))$
from zero to one and taking residues gives \eqref{resG} in the form
\begin{equation}\label{firstG}
 6\sum_{k=n}^{pn-1}G(k)
 =Q\int_0^1\mathop{\rm Res}\big(T(t)
      (P\Omega(t)-\lambda(t)\wedge\beta)\big)\,dt.
\end{equation}
Indeed the residue of $d(T(t)\beta)$ is zero. Here integration in $t$
means the linear functional $t^j\mapsto 1/(j+1)$ on series for which
the resulting sum converges.

For $D_{ij}\ne0$ define
\[
 a_{ij}=\frac{c_i\det(b_j,\tau_j)-c_j\det(b_j,\tau_i)}{D_{ij}},
 \qquad
 \gamma(t)=\sum_{D_{ij}\ne0} a_{ij}J_i l_j(t).
\]
Set $a_{ij}=0$ otherwise. All nonzero denominators are units since
$p>3$. We claim that
\[
 P\Omega(t)-\lambda(t)\wedge\beta=d\gamma(t).
\]
Indeed $l_j(t)$ is closed and proportional to $b_j$. Each product
$P_i l_j(t)$ on the left is wedged with $c_i\tau_j-c_j\tau_i$.
For $D_{ij}=0$ this gives zero because either $i=j$ or both
$c_i,c_j$ are zero. For $D_{ij}\ne0$ it gives
$a_{ij}dJ_i\wedge l_j(t)$, as claimed.
Applying integration by parts once more to \eqref{firstG} gives
\[
 6\sum_{k=n}^{pn-1}G(k)
 =-Q^2\int_0^1\mathop{\rm Res}\big(T(t)\lambda(t)\wedge\gamma(t)\big)\,dt .
\]
Consequently, with the integral two-form
$E=\int_0^1\lambda(t)\wedge\gamma(t)\,dt$,
\begin{equation}\label{secondG}
 6\sum_{k=n}^{pn-1}G(k)
 \equiv -Q^2\mathop{\rm Res}(R^Q E) \pmod{Q^3\Zp}.
\end{equation}
For convergence and this last reduction, the $j$th exponential term
with $j\ge1$ is divisible, after integration against any integral
polynomial of degree at most two, by $p$ to the power
\[
 jv_p(Q)-v_p(j!)-\lfloor\log_p(j+3)\rfloor\ge v_p(Q).
\]
The bound tends to infinity. The inequality is immediate for $j=1,2$,
and for $j\ge3$ follows from $v_p(j!)\le j/4$ and
$\lfloor\log_p(j+3)\rfloor\le j/2$.

\subsubsection*{An integral primitive criterion}
\begin{lemma}\label{criterionG}
Let $F\in\mathcal L$. Suppose that for every $q=p^r$, $r\ge1$,
\[
 [V^M y^N]F\in q\Zp\qquad(q\mid M,\ q\mid N)
\]
in the expansion at $V=0$ followed by $y=0$. Then for each $h\ge1$
there is an integral one-form $\Gamma_h$ over $\mathcal L$ such that
$FB\equiv d\Gamma_h\bmod p^h$.
\end{lemma}
\begin{proof}
Put $m=p^h$. Decompose $F$ uniquely as
\[
 F=\sum_{0\le a,b<m}V^a y^b F_{ab}(V^m,y^m),\qquad F_{ab}\in\mathcal L.
\]
Indeed $(1-U_i)^m$ differs from $1-U_i^m$ by a multiple of $p$,
so we can expand the inverse of $(1-U_i)^m$ geometrically at every
precision in terms of $(1-U_i^m)^{-1}$. Grouping Laurent monomials
by their residues gives the decomposition. Uniqueness and compatibility
follow from injectivity at each precision.
The term $(0,0)$ vanishes modulo $p^h$. For any other term let
$r=\min(v_p(a),v_p(b))$, with $v_p(0)=+\infty$. Its coefficient
$F_{ab}$ is divisible by $p^r$ by injectivity and the hypothesis.
If $v_p(a)=r$, the operator
\[
 a/p^r+(m/p^r)V\partial_V
\]
on $\mathcal L$ has an integral inverse by a convergent geometric
series, as $r<h$. Apply it to $F_{ab}/p^r$, obtaining $L$. Then
$d(V^a y^b L(V^m,y^m)d\log y)$ equals the given term times $B$.
If $v_p(b)=r$ use $y\partial_y$ and $-d\log V$ instead.
\end{proof}

\subsubsection*{The coefficients of the second integral}
We check the criterion for $F=E/B$. Fix $q=p^r$ and $M,N$ both
multiples of $q$. For any nonnegative rational $X$ let
\[
 H(X)=\sum_{1\le a<X,\ p\nmid a}\frac1{a^2}.
\]
All ensuing comparisons of sums are modulo $q$.
The sum over a full period is zero, since multiplication by $2$
permutes the units modulo $q$ and $3$ is a unit. Thus $H$ is periodic
with period $q$ on positive arguments. For nonnegative multiples
$A,B'$ of $q$ we have
\begin{equation}\label{thirdG}
 H(A)=H(A/2)=0,\qquad
 H(A/3)+H(B'/3)=0\quad\text{if }3\mid A+B'.
\end{equation}
Indeed reflect the summation variable about half the total length.
The possible midpoint at an integral multiple of $q/2$ is excluded
by $p\mid a$. The endpoints at integral multiples of $q/3$ also give
zero when they are integers.

At the origin,
\[
 J_i=-\sum_{a\ge1,\ p\nmid a}\frac{U_i^a}{a^2},\qquad
 l_i(t)=-b_i\sum_{a\ge1}\big(1-t\,\boldsymbol 1_{p\nmid a}\big)U_i^a .
\]
After grouping the two wedge orders, the summand for $J_i$ and
$l_j(t),l_k(t)$ with $j<k$ has determinant factor
\[
 K_{i;jk}=(a_{ik}c_j-a_{ij}c_k)D_{jk}.
\]
We suppress the common minus sign in the coefficient calculation.
Only pairs with $D_{jk}\ne0$ occur. Triples with two distinct vertical
indices $+,-$ have zero factor.

First suppose $i=j$ or $i=k$. The two independent vectors determine
the two total exponents uniquely. Each is a multiple of $q$, since
the determinant is a unit modulo $q$. When the repeated vector has
total exponent $A>0$, its two exponents have the form $a,A-a$ with
$p\nmid a$. The other exponent is divisible by $p$. Thus integration
in $t$ contributes $1/2$, the sign from $-y$ is fixed, and the sum
vanishes by $H(A)=0$.

For three distinct nonparallel vectors, let $u_i,u_j,u_k$ be positive
exponents giving the target $(M,N)$. Modulo $q$ they are proportional
to $(D_{jk},D_{ki},D_{ij})$, by taking determinants with the three
vectors. All three determinants are units. Thus either all exponents
are divisible by $p$, giving no contribution, or all are units and
the integral of $(1-t)^2$ is $1/3$. In the latter case we may use
any one exponent, say $u_i$, as the denominator variable. Summing the
three choices of the index of $J$ gives, apart from the sign of
$(-y)^{u_-}$ if present,
\begin{equation}\label{tripleG}
 \frac{C_{ijk}D_{jk}^2}{u_i^2},\qquad
 C_{ijk}=\frac13\left(
 \frac{K_{i;jk}}{D_{jk}^2}+\frac{K_{j;ki}}{D_{ki}^2}
 +\frac{K_{k;ij}}{D_{ij}^2}\right).
\end{equation}
Here $K_{i;jk}=K_{i;kj}$, so the definition does not require a
particular ordering.

We can assume $M>0$ since a nonzero contribution uses a nonvertical
vector. Let $j<k$ be the smallest and largest finite indices in a
triple. Put
\[
 d=k-j,\qquad A=N-jM,\qquad B'=kM-N,\qquad A+B'=dM .
\]
If the third index is finite, write it as $j+e$ with $0<e<d$ and let
its exponent be $v$. The other exponents are
$(B'-(d-e)v)/d$ and $(A-ev)/d$. If $d=2$, then $e=1$ and
$0<v<\min(A,B')$, $v\equiv A\bmod2$. This sum of $1/v^2$ over units
is zero by \eqref{thirdG}, since the even part of $H(X)$ is
$H(X/2)/4$.

If the third index is vertical with exponent $v$, the other exponents
are $(B'+v)/d$ and $(A-v)/d$. Hence
\[
 \max(0,-B')<v<A,\qquad v\equiv A\bmod d .
\]
For $d=1,2$ all the sums vanish as above since the two endpoints are
multiples of $q$. This works also with the sign $(-1)^v$ by separating
even and odd terms.

It remains to treat $j=-1,k=2$, so $d=3$. The following are all
required constants, by direct substitution into \eqref{tripleG}.
In each column the three ratios $K_{i;jk}/D_{jk}^2$ in that equation
are equal to the entry shown.
\[
 \begin{array}{c|rrrr}
 \text{third index }i&0&1&+&-\\\hline
 C_{i,-1,2}&-5/2&5/2&2&-2
 \end{array}
\]
For a residue $a$ modulo $3$ set
\[
 S_a(X)=\sum_{\substack{1\le v<X,\ p\nmid v\\ v\equiv a\bmod3}}v^{-2}.
\]
For every positive multiple $A$ of $q$,
\begin{equation}\label{pairG}
 S_A(A)=H(A/3)/9,\qquad S_{-A}(A/2)=-H(A/3)/9 .
\end{equation}
For the first formula write $v=A-3u$. For the second write
$v=3u-A$, giving $A/3<u<A/2$, and use \eqref{thirdG}.
The right sides of \eqref{pairG} depend only on $A\bmod3$
among multiples of $q$, by periodicity. In particular
\[
 \sum_{\substack{1\le v<A,\ p\nmid v\\v\equiv A\bmod3,\ v\ {\rm odd}}}
 \frac1{v^2}
 =S_A(A)-\frac14 S_{-A}(A/2)=\frac54 S_A(A).
\]

There are no terms if $A\le0$. If $B'\le0<A$, only vertical terms
can occur. Their sum is zero because the two endpoints $-B',A$
are congruent modulo $3$ and are multiples of $q$. This includes
$B'=0$, when $3\mid A$ and $S_A(A)=0$.
Finally let $A,B'>0$. After removing the common factor $9$ in
\eqref{tripleG}, the sum from all four triples is
\[
 -\frac52 S_A(\min(A,B'/2))
 +\frac52 S_{-A}(\min(A/2,B'))
 +4\cdot\frac54 S_A(A).
\]
The first sum without its prefactor is $S_A(A)$ in either case,
since $S_A(B'/2)=-H(B'/3)/9=H(A/3)/9$ by \eqref{thirdG}
and \eqref{pairG}. Likewise the second is $-S_A(A)$. The displayed
combination vanishes. This proves the coefficient criterion for $E/B$.

\begin{proof}[Proof of Proposition~\ref{strongG}]
Apply Lemma~\ref{criterionG} with $h=v_p(Q)$. Then
\[
 \mathop{\rm Res}(R^Q E)
 \equiv -Q\mathop{\rm Res}\big(R^Q d\log R\wedge\Gamma_h\big)
 \equiv0\pmod{Q\Zp}
\]
by integration by parts at $V=1$ followed by $y=0$. Now
\eqref{secondG} gives the assertion since $p>3$.
\end{proof}

\subsection{The harmonic sum and the first Bernoulli correction}\label{harmonic61}

Two further digits in Conjecture~61 are related. To avoid confusion
with central binomial coefficients, let $\mathcal B_j$ denote the
Bernoulli numbers, defined by $t/(e^t-1)=\sum_{j\ge0}\mathcal B_j t^j/j!$.
Locally write $H_k^{(s)}=\sum_{j=1}^k j^{-s}$, and put
\[
 \mathcal T_p=\sum_{k=0}^{p-1}G(k)H_k^{(2)},\qquad \mathcal L_p=\sum_{k=1}^{p-1}G(k).
\]
\begin{proposition}\label{harmG}
For every prime $p>3$ one has
\[
 \mathcal L_p-p^2\mathcal T_p\equiv-3p^3\mathcal B_{p-3}\pmod{p^4},
 \qquad \mathcal T_p\equiv0\pmod p .
\]
Consequently the last formula of \cite[Conjecture 61(ii)]{list},
$\mathcal T_p\equiv(5/3)p\mathcal B_{p-3}\bmod p^2$, is equivalent at each
prime to $\mathcal L_p\equiv-(4/3)p^3\mathcal B_{p-3}\bmod p^4$, the
height-one case of the second formula of \cite[(4.12)]{list}.
\end{proposition}
\begin{proof}
Use the Ap\'ery numbers and the finite products
\[
 A_m=\sum_{j=0}^m\binom mj^2\binom{m+j}j^2,\quad
 C_{m,k}=\binom mk\binom{m+k}k,\quad
 P_k=\prod_{j=1}^k(1-p^2/j^2).
\]
Take $C_{m,k}=0$ for $k>m$. By Sun's transform \cite[(2.8) and (2.9)]{gn},
$\sum_{k=0}^m(-1)^k C_{m,k}g_k=(-1)^m A_m$.
Summing this identity with weights $(-1)^m(2m+1)$ for $0\le m<p$ gives
\[
 \sum_{k=0}^{p-1} P_k g_k
 =\frac1p\sum_{m=0}^{p-1}(2m+1)A_m=:\mathcal W_p.
\]
Indeed $(2m+1)C_{m,k}=(m-k)C_{m,k}+(m+1-k)C_{m+1,k}$
telescopes with alternating signs, and
$(-1)^k(p-k)C_{p,k}=pP_k$ for $k<p$. Adding the transform
at $m=p-1,p$ and using
$(-1)^k(C_{p,k}+C_{p-1,k})/2=P_k-P_{k-1}$ for $1\le k\le p$
gives
\[
 \frac{A_{p-1}-A_p}{2}
 =1+\sum_{k=1}^p(P_k-P_{k-1})g_k
 = \mathcal W_p-\sum_{k=0}^{p-1}P_k g_{k+1},
\]
since $P_p=0$. By Lemma~\ref{moments},
\begin{equation}\label{aperyG}
 6\sum_{k=0}^{p-1}P_kG(k)=\frac52(A_p-A_{p-1})-4\mathcal W_p .
\end{equation}

We use Sun's weighted Ap\'ery congruence \cite[(1.6)]{SunApG} and the
harmonic congruence recalled in its proof \cite[p.~18 of the preprint]{SunApG},
\[
 \mathcal W_p\equiv1+\frac76 p^3\mathcal B_{p-3}\pmod{p^4},
 \qquad H_{p-1}^{(2)}\equiv\frac23p\mathcal B_{p-3}\pmod{p^2}.
\]
Factoring $C_{p,k}^2-C_{p-1,k}^2$ gives
\[
 A_p-A_{p-1}=\binom{2p}p^2+
 4p^3\sum_{k=1}^{p-1}\frac{P_{k-1}^2}{k^3}
 \equiv \binom{2p}p^2\pmod{p^4},
\]
as $H_{p-1}^{(3)}\equiv0\bmod p$ by pairing $k$ with $p-k$.
The same pairing gives $2H_{p-1}^{(1)}\equiv-pH_{p-1}^{(2)}\bmod p^3$.
Expanding $\binom{2p}p/2=\prod_{k<p,\ k\ge1}(1+p/k)$ therefore
gives $1-p^2H_{p-1}^{(2)}$ modulo $p^4$. Thus
\[
 A_p-A_{p-1}\equiv 4-\frac{16}3p^3\mathcal B_{p-3}\pmod{p^4}.
\]
Now use $P_k\equiv1-p^2 H_k^{(2)}\bmod p^4$ for $k<p$ in
\eqref{aperyG}, together with $G(0)=1$. This proves the first
congruence. Proposition~\ref{strongG} gives $p^3\mid \mathcal L_p$,
which proves the second. The equivalence follows by substitution.
\end{proof}
This reduces the harmonic formula to one evaluation at height one. The identity by itself
does not evaluate the higher Bernoulli corrections.

We obtain one further digit when $p\ge7$.
Define $D_k=\sum_{1\le a<b\le k}1/(a^2b^2)$. Then
\begin{equation}\label{strongharmG}
 \mathcal L_p-p^2\mathcal T_p+p^4\sum_{k=0}^{p-1}G(k)D_k
 \equiv-\frac92p^2H_{p-1}^{(2)}\pmod{p^5}.
\end{equation}
Indeed $H_{p-1}^{(4)}\equiv0\bmod p$ by the power sum over the
multiplicative group. Pairing as before now gives
$H_{p-1}^{(3)}\equiv0\bmod p^2$ and
$2H_{p-1}^{(1)}\equiv-pH_{p-1}^{(2)}\bmod p^4$.
In the logarithm of $\binom{2p}p/2$ the terms of orders three and
four therefore vanish modulo $p^5$. The remaining terms give
$-p^2 H_{p-1}^{(2)}$ modulo $p^5$, so
$A_p-A_{p-1}\equiv4-8p^2H_{p-1}^{(2)}\bmod p^5$.
Wang's refinement \cite{WangApG} gives
$\mathcal W_p\equiv1-(7/2)pH_{p-1}^{(1)}\bmod p^5$.
Substitution into \eqref{aperyG} and expansion of $P_k$ gives
\eqref{strongharmG}.

\subsection{The Bernoulli digit at height one}\label{oneG}
We now prove the evaluation left by Proposition~\ref{harmG}.
All harmonic subscripts below are ordinary integer cutoffs except
where reduction of the argument is explicitly indicated.
Write $B=\mathcal B_{p-3}$ in this subsection.

\begin{proposition}\label{oneG61}
For every prime $p>3$,
\[
 \mathcal L_p\equiv-\frac43p^3 B\pmod{p^4},
 \qquad \mathcal T_p\equiv\frac53 pB\pmod{p^2}.
\]
\end{proposition}

\subsubsection*{A diagonal and a finite square}
In the notation of Section~\ref{cubic61} set $X=1/V$, $Y=Vy$, and
\[
 A=\frac{(1-X^2Y)(1-XY^2)}{(1-X)(1-Y)},\qquad
 W=5\left(1+\frac X{1-X}+\frac Y{1-Y}\right)
       -\frac{4XY}{1-X^2Y^2}.
\]
For every positive integer $q$ one has
\begin{equation}\label{diag61}
 [X^qY^q]A^q W=5+6\sum_{k=0}^{q-1}G(k).
\end{equation}
Indeed the residue at $V=1$ of $(R^q-1)\Omega$ is the difference
of the constant terms in $V$ outside and inside that pole.
For instance fix $0<|y|<1$ over the complex numbers and expand
on $1<|V|<1/|y|$ and $0<|V|<1$, respectively. The inside term
is zero since $R(0,y)=1$. On the outer annulus $R=A/(XY)$ and
$\Omega=W\,d\log V\wedge d\log y$. Taking the constant coefficient
in $y$ as well gives \eqref{diag61}, since $[X^0Y^0]W=5$.
All series manipulations also follow by Laurent expansion.

For the rest of the calculation put $q=p$ and set
\[
 f_m(y)=[t^m]\left(\frac{1-yt}{1-t}\right)^p
 =\sum_{j=0}^m(-1)^j\binom pj\binom{p+m-j-1}{m-j}y^j .
\]
With $X=t,Y=y/t$ the constant term in $t$ of $A^p$ is
$\sum_{m\ge0}y^m f_m(y)^2$. The extra factor $t/(1-t)$ in the
first series replaces $f_m$ by $(m f_m-y f'_m)/p$ by applying
$t\partial_t-y\partial_y$ before extracting the coefficient.
The second factor gives the same replacement by symmetry.
Taking the $y^p$ coefficient therefore yields
\begin{equation}\label{fmsquare}
 [X^pY^p]A^pW=
 \sum_{m=0}^p [y^{p-m}]
 \left(\frac{15m}{p}-\frac{4y}{1-y^2}\right) f_m(y)^2 .
\end{equation}
The two endpoints contribute $-4+15\binom{2p-1}p^2
\equiv11-20p^3B\bmod p^4$ by the calculation in
Proposition~\ref{harmG}.

\subsubsection*{The two interior coefficients}
Write $H_a=H_a^{(1)}$. For $v\in\Fp^\times$ define
\[
 h(v)=H_{\bar v-1}+\frac1{2v},\qquad
 J(v)=2h(v)-h(v/2),
\]
where $\bar v$ is the representative in $[1,p-1]$. These functions
are even by reflection of the harmonic sum. Put $d=\lfloor p/3\rfloor$,
$l=\lfloor p/6\rfloor$, $e=(p-1)/2$ and split the indices into
$I_1=(e,p)$, $I_2=(d,e]$, $I_3=[1,d]$.
The term of \eqref{fmsquare} at $1\le m<p$ is, modulo $p^4$,
\[
 \frac{p^2}{m^2}C_m+\frac{p^3}{m^2}(D_m+E_m).
\]
With brackets denoting indicators the coefficients are
\begin{align*}
 C_m&=15[m\in I_1]-5[m\in I_2]
 -4\big([2\mid m]-2[m\le e]+[m\le d][2\mid m]\big),\\
 D_m&=\begin{cases}
 -20h(m)+20h(2m)&m\in I_1,\\
 -10h(m)+20h(2m)-10h(3m)&m\in I_2,\\
 0&m\in I_3,
 \end{cases}\\
 E_m&=-4\big((-1)^m J(m)+J(2m)-J(u)\big)\quad(m\notin I_3),
 \qquad E_m=0\quad(m\in I_3),
\end{align*}
where $u=p-m$ on $I_1$ and $u=3m-p$ on $I_2$.

Here are details of the expansion. Put $U=1-y^m$ and
\[
 V_m=H_{m-1}(1+y^m)-
 \sum_{j=1}^{m-1}\left(\frac1j+\frac1{m-j}\right)y^j .
\]
Then $m f_m/p\equiv U+pV_m\bmod p^2$. More precisely for $0<j<m$,
\[
 [y^j]f_m\equiv
 -\frac{p^2}{j(m-j)}\{1+p(H_{m-j-1}-H_{j-1})\}\pmod{p^4}
\]
by expansion of the two binomial factors. For the first weight
in \eqref{fmsquare} there is no contribution on $I_3$.
Otherwise $0<u<m$. Put $z=m-u$, $M=H_{m-1}$, $L=H_{u-1}$,
$N=H_z$. The product of two interior terms, after removing $p^3$,
is
\[
 15m\sum_{j=1}^{u-1}\frac1{j(m-j)(u-j)(m-u+j)}
 =\frac{30}m\left(\frac L u+\frac{M-N}{2m-u}
                        +\frac{L-M+N}z\right).
\]
For $I_2$ reflect both indices about $m/2$ first.
The equality follows by splitting $m/(j(m-j))=1/j+1/(m-j)$.
For a product with one endpoint the leading term divided by $p^2$
is $-30/(uz)$ on $I_1$ and $30/(uz)$ on $I_2$.
Write $u=u_0\pm p$ with $u_0=-m,3m$ respectively and expand
$1/(uz)$ to first order. The constant terms are $15/m^2,-5/m^2$.
In both cases the remaining coefficient of $p^3$ is
\[
 -\frac{30}{uz}\left(M-L+N-\frac1u\right)\pmod p.
\]
Indeed the endpoint factors after removing $\pm p/m$ are
$1\pm pM$ to first order. Substitution of
$M=h(m)-1/(2m)$, $L=h(u)-1/(2u)$ and $N=h(z)+1/(2z)$
into the last two displays gives $D_m/m^2$.

For the second weight, $U^2$ gives the three indicators multiplied
by $-4$. The polynomial $UV_m$ changes sign on reversal at length
$2m$, so the sum of its coefficients in either parity is zero.
Consequently the selected parity sum at $p-m$ vanishes on $I_3$,
and on both other intervals it is
\[
 [2\mid m]H_{m-1}-
 \sum_{\substack{0<j<u\\ j\equiv m\bmod2}}
 \left(\frac1j+\frac1{m-j}\right).
\]
To evaluate it put
$D(v)=H_{\lfloor(v-1)/2\rfloor}+[2\mid v]/v$ for $0<v<p$.
For even $v$ this equals $h(v/2)$, and for odd $v$ it equals
$J(v)+H_e$ by separating even and odd terms in $H_{v-1}$.
The sum of $1/(m-j)$ is
$(D(m)-[2\mid m]/m-D(z))/2$ since $z$ is odd.
The sum of $1/j$ is $D(u)/2$ for even $m$ and
$h(u)-D(u)/2$ for odd $m$. Substitution gives
$((-1)^mJ(m)+J(2m)-J(u))/2$. The factor $-8$ from $2UV_m$
gives $E_m$.

\subsubsection*{Reduction to a weight-three identity}
The quadratic coefficient satisfies
\[
 \sum_{m=1}^{p-1}\frac{C_m}{m^2}
 =15H_{p-1}^{(2)}-13H_e^{(2)}+5H_d^{(2)}-H_l^{(2)}
 \equiv-16p B\pmod{p^2}.
\]
Indeed $H_e^{(3)}=-2B$, $H_d^{(3)}=-4B$ modulo $p$ by summing
$j^{p-4}$ and applying Bernoulli multiplication at $1/2$ and $1/3$.
Reflection and Proposition~\ref{harmG} give
$H_e^{(2)}\equiv7pB/3\bmod p^2$.
For $H_l^{(2)}$ take four times the even part of $H_d^{(2)}$,
writing the odd terms as $p-2j$ for $d<j\le e$. This gives
$5H_d^{(2)}-H_e^{(2)}-p(H_e^{(3)}-H_d^{(3)})$ modulo $p^2$.

Set $T_{a,c}=\sum_{0<m<ap/6} h(cm)/m^2$ for $1\le a,c\le3$.
We have $T_{3,c}=c^2 B/2$ by evenness and change of index.
Indeed $\sum_m h(m)/m^2=B$ over $1\le m<p$. The cubic reciprocal
sum is zero and $\sum H_{m-1}/m^2=B$ follows by writing
$H_{m-1}=\sum_{i<m}i^{p-2}$ modulo $p$ and applying the power sum
formula. Only the degree-two term in $m$ survives after division
by $m^2$ and summation, with coefficient $-B$.

Write $I_c=T_{3,c}-T_{2,c}$. The sum of $D_m/m^2$ is
$30B-10I_1+20I_2-10I_3$, where here $I_c$ denotes a sum, not an interval.
For $E_m$, use
\[
 \sum_{m\le d}\frac{(-1)^mJ(m)}{m^2}
 = T_{1,2}-2T_{2,1}-\tfrac14 T_{1,1}+\tfrac14 I_1,\qquad
 \sum_{d<m\le e}\frac{h(3m/2)}{m^2}
 =\tfrac14(T_{2,3}-T_{1,3}).
\]
The first follows by taking twice the even part minus the total,
substituting $m=2j$ or $p-2j$ in the half argument. The second
uses the same substitution, with $p/6<j<p/3$.
The alternating sum over the full range is zero. The sum of
$(J(2m)-J(m))/m^2$ over the upper half is $21B/8$.
Combining terms gives
\begin{equation}\label{weight36}
 \sum_{m=1}^{p-1}\frac{D_m+E_m}{m^2}
 =32B+4T_{1,2}-T_{1,1}+T_{1,3}-3T_{2,1}-12T_{2,2}+T_{2,3}.
\end{equation}
We prove that the right side is $28B$.

\subsubsection*{Six residue classes}
Give $j$ the colour $a\in\mathbb Z/6$ if $j\equiv ap\bmod 6$.
Use the following sums on $1\le i<j<k<p$ with colours in
the displayed order, using just the required number of indices:
\[
 X_{ab}=\sum\frac1{ij^2},\quad Y_{ab}=\sum\frac1{i^2j},\quad
 U_{abc}=\sum\frac1{ijk},\quad Z_a=\sum\frac1{i^3}.
\]
Put $L_a=\sum 1/i$, $M_a=\sum 1/i^2$, $N_{ab}=\sum 1/(ij)$
with the same convention, and write $P_{ab}=L_a M_b$,
$Q_{abc}=L_a N_{bc}$. We use commas to separate compound subscripts.
The following definitions eliminate auxiliary symbols:
\begin{align*}
 Z_a&=(t_a-t_{1-a})B/648,\qquad t=(1,91,13,7,13,91),\\
 Y_{ab}&=-X_{1-b,1-a},\qquad
 P_{ab}=X_{ab}-X_{1-a,1-b}+[a=b]Z_a,\\
 Q_{abc}&=U_{abc}+U_{bac}+U_{bca}+[a=b]Y_{bc}+[a=c]X_{bc}.
\end{align*}
For the first formula sum $i^{p-4}$ on a progression of step six.
The two endpoint values of the Bernoulli polynomial of index $p-3$
are at the fractions with numerators $ap,(a-1)p$ reduced modulo six.
Multiplication at $1/2,1/3,1/6$ gives $7B,13B,91B$ respectively,
and reflection removes the sign of $p\bmod 6$. The remaining formulas
follow from reversing the order or multiplying the sums.

The expression for $T_{a,c}$ with $a=1,2$ is
\begin{equation}\label{TT61}
 T_{a,c}=\frac{216}{c}\sum_{i=0}^{a-1}
 \sum_{\substack{0\le b<6\\6/c\mid b}}
 \left(X_{b-i,-i}+\tfrac12[b=0] Z_{-i}
      +\sum_{j=0}^{i-1}P_{b-j,-i}\right).
\end{equation}
Indeed $cm<p$ here. In $h(cm)$ multiply the inner index by $6/c$
and the outer index $m$ by $6$. The new indices are ordered with
half weight at equality, the second one below $ap$. Split both at
$p$. The first index cannot be $p$ because $6/c\ge2$ and $p>3$.
Equal blocks give $X$ and the half diagonal, and distinct blocks
give $P$.

\subsubsection*{Relations used in the certificate}
All expressions in the following list vanish. Colour indices range
from zero to five in lexicographic order. Within each displayed
group use the indicated rows consecutively at each tuple.
\begin{align*}
 0:\quad &\sum_{a,b}X_{ab}-B.\\
 1\text{--}72:\quad&
 X_{a,1-b}-X_{a,a+b}-X_{b,a+b}+X_{1-a-b,1-b},\\
 &P_{ab}+P_{1-a,b}.\\
 73\text{--}78:\quad&\sum_b P_{ab}.\\
 79\text{--}84:\quad&P_{0b}+P_{3b}-2(P_{0b}+P_{-1,b}).\\
 85\text{--}87:\quad&
 \sum_{i=0,3}\ \sum_{j=b,b+3}X_{ij}
 -8(X_{0,2b}+X_{-1,2b-1}+P_{0,2b-1})\quad(0\le b<3).
\end{align*}
The first equality was used above. For the second sum over $x+y<p$
with colours $a,b$ and use
\[
 \frac1{xy^2}=\frac1{x(x+y)^2}+\frac1{y(x+y)^2}
              +\frac1{y^2(x+y)}.
\]
The left side uses the substitution $j=p-y$. Reflection gives
$L_{1-a}=-L_a$, and $\sum_bM_b=0$. The last two groups follow
by doubling indices originally in specified classes modulo three
and splitting the new range at $p$. The factors $2,8$ restore
the original weights.

Put $\kappa=(1,0,-1,-1,0,1)$, extended periodically. The next
two rows are
\begin{align*}
 88:\quad&
 \sum_{a,b}\big((\kappa_{-b}-1)X_{ab}-\kappa_b Y_{ab}\big),\\
 89:\quad&
 \sum_{a,b}(\kappa_{-2b}-\kappa_{-b})X_{ab}\\
 &+\sum_{a,b,c}(\kappa_{c+b}-\kappa_{c+b-1}
                       +\kappa_{c+b-a-1})U_{abc}.
\end{align*}
We prove them below. The remaining groups are
\begin{align*}
 90\text{--}953:\quad&
 U_{abc}+U_{1-c,1-b,1-a},\\
 &U_{b,b+c,1-a}+U_{a,a+b,a+b+c}
       +U_{b,a+b,a+b+c}+U_{b,b+c,a+b+c},\\
 &Q_{abc}+Q_{1-a,b,c},\\
 &Q_{c,a,1-b}+Q_{c,a,a+b}+Q_{c,b,a+b}.\\
 954\text{--}989:\quad&\sum_i\kappa_i Q_{iab}.
\end{align*}
The first and third rows use reflection. For the second use
$x+y+z<p$, with successive colours $a,b,c$, and split
$1/(xy(y+z))$ into the three terms
\[
 \frac1{x(x+y)(x+y+z)}+\frac1{y(x+y)(x+y+z)}
       +\frac1{y(y+z)(x+y+z)} .
\]
On the left replace $x$ by $p-x$ in the last position.
The fourth follows by splitting $1/(xy)$ on $x+y<p$ and multiplying
by $L_c$. The last follows from the finite logarithm below.

\subsubsection*{Reflection at a sixth root}
Work in $\Fp[\zeta]/(\zeta^2-\zeta+1)$, with the notation meaning
the rank-two algebra even when the polynomial splits. The constant
coordinate of $\zeta^{pj}$ in the basis $1,\zeta^p$ is $\kappa_j$.
The finite logarithm $\ell(s)=\sum_{k=1}^{p-1}s^k/k$ satisfies
$\ell(1-s)=\ell(s)$ and $\ell(\zeta)=\ell(\zeta^{-1})=0$.
Indeed reduce $(1-s^p-(1-s)^p)/p$ as an integral polynomial,
using $1-\zeta=\zeta^{-1}$ already in characteristic zero.
Taking the constant coordinate gives the last group above.

Write $H_{ij}(s)=\sum_{1\le k<m<p}s^m/(k^i m^j)$
and $\ell_2(s)=\sum_{m=1}^{p-1}s^m/m^2$. Then
$H_{11}(1-s)=-\ell_2(s)$ by differentiation and the value at zero,
since $H_{11}(1)=0$ and $H'_{11}(s)=\ell(s)/(1-s)$.
Differentiation once more gives
$H_{12}(1-s)=H_{12}(1)+H_{21}(s)$, as
$H'_{21}(s)=\ell_2(s)/(1-s)$. Degrees are below $p$.
At $s=\zeta$ this proves row 88.

For row 89 define $F_\emptyset(s)=1$, and let
$F_{r,v}(s)$ be the polynomial of degree below $p$ with zero
constant and derivative equal to $F_v(s)/(s-r)$ truncated through
degree $p-2$ at zero. Letters are $0,1,\zeta,\zeta^{-1}$,
and the last letter is nonzero. In particular for $r\ne0$
\[
 F'_{r,v}(s)=\frac{F_v(s)}{s-r}
  - (s/r)^p\left(\frac1{s-r}-\frac1s\right)F_v(r).
\]
This follows by cancelling the pole at $r$ and comparing degrees.
For $r=0$ the derivative is $F_v(s)/s$.
Set $r=\zeta$, $t=1-r$ and $\xi=r^{-p}$. Substituting $1-s$
and retaining degrees through $p-2$ in derivatives gives
\begin{align*}
 F_r(1-s)&=F_r(1)+(1-\xi)F_t(s)+\xi F_1(s),\\
 F_{r,r}(1-s)&=F_{r,r}(1)+(1-\xi)F_{t,t}(s)+\xi F_{t,1}(s).
\end{align*}
Here $F_r(1)=-\ell(1/r)=0$ and $F_r(r)=-\ell(1)=0$.
Integration with the transformed letter zero gives
\[
 F_{0,r,r}(1-s)=F_{0,r,r}(1)+F_{r,r}(1)F_1(s)
 +(1-\xi)F_{1,t,t}(s)+\xi F_{1,t,1}(s).
\]
At $s=r$ the middle product vanishes. A nonzero outer letter $v$
contributes $-v^{i-j}/j$ on passing from index $i$ to $j>i$,
starting at index zero. A zero outer letter divides by the current
index. Thus the two terms on the left after subtracting the constant
use powers $r^{-2j},r^{-j}$ of weight $(1,2)$.
The triple terms use $-r^{k+j}$ and $-r^{k+j-i}$, respectively.
Taking the constant coordinate proves row 89.

\subsubsection*{Exact certificate and conclusion}
Let $R_i$ be the rows above, starting at zero. Regard them as vectors
in the $253$ formal coordinates $X_{ab},B,U_{abc}$.
Substitute \eqref{TT61} and let $D$ be the right side of
\eqref{weight36} minus $28B$. The following finite identity gives
a certificate over $\mathbb Z[1/6]$:
\[
                  \sum_i w_iR_i=9D .
\]
Here are all nonzero pairs $(i,w_i)$, in order. The identity can
be checked by adding the indicated rows in each column, with no
division depending on the prime. The accompanying \texttt{six.py}
performs these additions.
\begingroup\scriptsize
\begin{verbatim}
(0,-710),(1,2738),(2,-899),(5,-2470),(6,1839),(7,22070),
(8,13125),(15,1648),(17,9704),(25,2792),(26,4244),(27,284),
(29,-3754),(30,5778),(32,6798),(37,2846),(38,-10617),(39,-5222),
(42,5805),(44,5331),(57,-5152),(67,3142),(73,-1467),(75,2934),
(76,1467),(79,612),(81,-774),(85,1296),(88,54),(89,1080),
(91,-4340),(92,2500),(93,380),(94,1700),(96,-310),(98,17340),
(99,-5040),(100,490),(101,2270),(102,-29220),(103,7020),(104,16380),
(105,-7980),(106,-22800),(107,-1530),(108,19260),(109,-15900),(110,-11120),
(111,6810),(112,6250),(113,4470),(116,310),(119,-7240),(122,9120),
(123,7920),(124,2740),(125,2460),(126,-9660),(127,-3960),(128,-9780),
(129,13860),(130,-10980),(131,7200),(132,-13980),(133,31380),(134,-1440),
(136,2520),(137,-15180),(138,5460),(139,3870),(140,-2990),(141,-780),
(142,810),(143,2040),(145,-9280),(146,-90),(147,1560),(149,-2940),
(150,-11340),(151,-2160),(152,-23220),(153,-14520),(154,-4320),(155,780),
(156,-4800),(157,1560),(158,2580),(159,4330),(160,660),(161,-1080),
(162,-13440),(163,-11250),(164,-3360),(165,-11700),(166,-30090),(167,-7080),
(169,4080),(170,-1560),(171,-2640),(172,-12240),(173,10080),(174,-6390),
(175,10620),(177,7860),(178,16440),(179,5010),(180,-10440),(181,-120),
(182,3240),(183,-4320),(184,8040),(185,-1080),(186,-12000),(187,12510),
(188,4080),(189,5580),(191,1440),(193,-8280),(194,-6840),(195,-7740),
(196,-5640),(197,1560),(198,-10020),(200,7740),(201,2040),(203,-1560),
(205,-7620),(206,-900),(207,120),(208,9900),(209,7320),(210,2040),
(211,-6030),(212,1770),(213,-3060),(215,900),(217,5040),(218,-1380),
(220,2460),(221,1080),(222,7200),(224,5760),(225,2160),(226,-5520),
(228,4560),(229,6240),(231,-5160),(233,3660),(239,-700),(243,-2220),
(247,540),(251,2940),(255,-620),(261,-1560),(263,-760),(267,9840),
(269,4130),(271,6120),(273,5640),(277,7560),(281,-690),(285,16260),
(287,1140),(291,-3240),(293,-4260),(294,17640),(295,4740),(297,-5520),
(298,-24960),(301,-5520),(302,-10140),(303,-60),(305,-1200),(309,-1620),
(311,600),(314,4440),(315,9300),(317,2400),(321,4680),(323,2640),
(325,3060),(326,8400),(327,-2400),(329,-3360),(333,-19860),(338,-6360),
(341,2880),(342,-4800),(343,360),(345,-1200),(347,2280),(349,-4380),
(351,-2940),(353,-4920),(362,660),(366,5520),(367,-960),(369,-2760),
(370,15720),(371,4440),(373,-9840),(375,-240),(387,-2520),(391,2160),
(392,-6480),(393,21000),(396,-6480),(411,120),(437,-1800),(441,-960),
(442,-1680),(443,-240),(444,360),(445,-1920),(447,1800),(460,-2160),
(461,2880),(463,1800),(465,2400),(467,-240),(469,2280),(484,-1080),
(488,1080),(543,-360),(563,-720),(583,-360),(604,-3240),(954,720),
(956,-2880),(957,-720),(959,-1440),(963,-720),(970,-1440),
\end{verbatim}
\endgroup
\begin{proof}[Proof of Proposition~\ref{oneG61}]
All rows vanish and $9$ is a unit. Thus the cubic coefficient in
\eqref{weight36} is $28B$. Combining the endpoints and the two
interior coefficients gives $11+(-20-16+28)p^3 B$ modulo $p^4$
in \eqref{fmsquare}. By \eqref{diag61} this equals $11+6\mathcal L_p$.
Proposition~\ref{harmG} now gives the harmonic formula.
\end{proof}

\subsection{Propagation of the Bernoulli term}\label{heightG61}

We now show that the normalized residue is independent of the height.
In the proof, it is essential to retain terms from two different
mixed products. Neither mixed product alone gives the required correction.

\begin{proposition}\label{allG61}
For every prime $p>3$ and every integer $r\ge1$,
\[
 \frac{1}{p^{3r}}\sum_{k=p^{r-1}}^{p^r-1}G(k)
 \equiv-\frac43\mathcal B_{p-3}\pmod p .
\]
\end{proposition}

Throughout this subsection write $B=\mathcal B_{p-3}$,
$\chi(a)=(\frac a3)$, $q=p^{r-1}$ and $Q=pq$.
Use $A,W$ from \eqref{diag61}. Let $[m,n]$ mean coefficient extraction
at $X^mY^n$, and let $\mathcal C$ select $[pm,pn]$ as the new
coefficient at $(m,n)$. Write
\[
 C=X^2Y,\qquad D=XY^2,\quad
 P_s=\sum_{\substack{j\ge1\\s\nmid j}}
       \frac{X^j+Y^j-C^j-D^j}{j},\qquad P=P_p .
\]
Thus $P_1=0$. Three auxiliary series are
\begin{equation}\label{heightSeries}
 a=\frac{\mathcal C(PW)}{p^2},\qquad
 b=\frac{\mathcal C(P^2W)}{2p},\qquad
 d=\frac{\mathcal C(P^3W)}6 .
\end{equation}
An index pair on a series denotes its coefficient.

\subsubsection*{Separating the two axes}
The logarithmic expansion of $A$ gives
\[
 A^Q=A(X^p,Y^p)^q\exp(QP),\qquad
 A^q=A(X^q,Y^q)\exp(qP_q).
\]
Both are identities of formal power series. Since $\mathcal CW=W$,
\eqref{diag61} gives, modulo $p$ after division by $Q^3$,
\begin{equation}\label{separateG}
 \frac6{Q^3}\sum_{k=q}^{Q-1}G(k)
 \equiv ([q,q]+[q,0]+[0,q])\,
 e^{qP_q}\left(\frac a{q^2}+\frac bq+d\right).
\end{equation}
Indeed $[1,0]A=[0,1]A=1$, the parenthesis has zero constant term,
and the terms of $\exp(QP)$ of degrees $j\ge4$ carry
$Q^{j-3}/j!\in p\Zp$ after division. The two axes in
\eqref{separateG} are equal. Each contributes
\begin{equation}\label{axesG}
 5\left(\binom{2Q}{Q}-\binom{2q}q\right)/Q^3\equiv-20B/3\pmod p .
\end{equation}
In fact $A(X,0)^QW(X,0)=5(1-X)^{-Q-1}$. The binomial ratio
is the product of $1+Q/i$ over $1\le i<Q$, $p\nmid i$.
Pairing $i,Q-i$ in the logarithm gives $-Q^2\sum i^{-2}$
modulo $pQ^3$, since $\sum i^{-3}$ is zero modulo $p$.
Now use the first column of \eqref{cutoffG} below and
$\binom{2q}q\equiv2\bmod p$.

\subsubsection*{Sums with a cut at a rational multiple of a prime power}
For $\ell=p^s$, $s\ge1$, set
$H_j(x)=\sum_{1\le i<x,\ p\nmid i} i^{-j}$.
If $z=u/v>0$ is in lowest terms with $v=1,2,3,4,6$, then
\begin{equation}\label{cutoffG}
 H_3(\ell z)\equiv \nu_v B\pmod p,\qquad
 \begin{array}{c|rrrrr}v&1&2&3&4&6\\\hline
 \nu_v&0&-2&-4&-9&-30\end{array}
\end{equation}
and for $v=1,2,3,6$ we have
\begin{equation}\label{cutoffGtwo}
 H_2(\ell z)\equiv
 \rho_v\chi(u)\mathfrak c_\ell+
       (2/3-2\nu_v)\ell z B \pmod{p\ell},
 \qquad (\rho_1,\rho_2,\rho_3,\rho_6)=(0,0,1,5).
\end{equation}
Here $\mathfrak c_\ell=H_2(\ell/3)-(26/9)\ell B$.
For \eqref{cutoffG}, sum $i^{p-4}$ by the Bernoulli polynomial
formula. The result is
$(\mathcal B_{p-3}(\lceil\ell z\rceil)-B)/(p-3)$ modulo $p$.
The argument reduces to zero or a reduced fraction with denominator
$v$ modulo $p$. Reflection and the multiplication formula for
Bernoulli polynomials give the five entries.

For \eqref{cutoffGtwo}, $H_2(p)\equiv(2/3)pB\bmod p^2$ was used
in Proposition~\ref{harmG}. Splitting at multiples of $\ell$ in
$H_2(p\ell)$ gives $pH_2(\ell)$ modulo $p^2\ell$. Indeed the
linear error contains $\ell\sum_{j=0}^{p-1}j$ times $H_3(\ell)$,
and the quadratic term contains $\ell^2\sum_{j=0}^{p-1}j^2$.
Both vanish to the stated precision, as do the higher terms.
Consequently $H_2(\ell)\equiv(2/3)\ell B\bmod p\ell$.
On translating $z$ by one the increment in $H_2(\ell z)$ is
$H_2(\ell)-2\ell H_3(\ell z)$ modulo $p\ell$. Reflection gives
\[
 H_2(\ell z)+H_2(\ell(1-z))+2\ell H_3(\ell(1-z))
 \equiv H_2(\ell)\pmod{p\ell}\qquad (0<z<1).
\]
This proves the formula except at sixths. Splitting $H_2(\ell/3)$
into even terms and terms $\ell-2j$ gives
\[
 4H_2(\ell/3)\equiv H_2(\ell/6)+H_2(\ell/2)-H_2(\ell/3)
 +\ell(H_3(\ell/2)-H_3(\ell/3))\pmod{p\ell},
\]
which supplies the remaining constant.

\subsubsection*{The coefficients of degrees one and two}
For every power $t$ of $p$, including one, we claim
\begin{equation}\label{abValG}
 a_{tm,tn}\in t^2\Zp,\qquad b_{tm,tn}\in t\Zp
 \quad (m,n\ge0).
\end{equation}
Moreover $a$ is supported on the axes, and
\begin{equation}\label{aG}
 a_{tm,0}/t^2\equiv -5m^2B/3\pmod p.
\end{equation}
Indeed, distinct directions from the four monomials of $P$
and the three directions of $W$ are independent modulo $p$,
so one factor from $P$ can occur only on a repeated axis.
With $\ell=pt$, $a_{tm,0}=5H_1(\ell m)/p^2$ for $m>0$.
Pairing as for \eqref{axesG} gives \eqref{aG}.

Here are details of the two-factor calculation. They will also give
the values required in the interior of the square.
For $0<m\le n$, $n\ne2m$, we write
\begin{equation}\label{betaG}
 b_{tm,tn}/t\equiv\beta(m,n) B\pmod p.
\end{equation}
The following rules compute $\beta$ without dividing by $B$.
For a rational cutoff $e>0$ and integers $z,w$ with $p\nmid w$, denote by
$J(e,z,w)$ the sum of $1/(i(\ell z-wi))$ over
$1\le i<\ell e$, $p\nmid i$. Take the value zero for $e\le0$.
Add a subscript $j$ for the further restriction $i\equiv j\bmod 2$.
Thus $J_0(e,z,w)=J(e/2,z,2w)/2$ and $J_1=J-J_0$,
with subscripts always read modulo two. The expansion is
\begin{equation}\label{jruleG}
 J(e,z,w)\equiv -H_2(\ell e)/w-\ell z H_3(\ell e)/w^2
 \pmod{p\ell}.
\end{equation}
For $M,N>0$ define
\begin{align*}
 I(M,N)={}&\tfrac52(1+\boldsymbol1_{M>2N})J(N,N,1)
 -5J(\min(M/2,N),N,1)\\
 &-5J(\min(N/2,M),N,2)\\
 &+\boldsymbol1_{2M>N}\left(
 \tfrac52\boldsymbol1_{2\mid N}J(N/2,N/2,1)
 +5J(N/2,N,2)-5J((2N-M)/3,N,2)\right).
\end{align*}
The term with $z=N/2$ is included only for even $N$.
Put $f=n-m$ and define
\begin{align*}
 K(m,n)={}&-2\boldsymbol1_{2\nmid m}J(f,f,1)
 +4J_{1-m}(\min(f,m),f,1)\\
 &-2\boldsymbol1_{2\nmid(m-f)}J(f,f,1)\boldsymbol1_{m>f}
 -4J_{1-m}(m,f,-1)\\
 &+4\boldsymbol1_{2\nmid m}J(m/2,f,-1)
 +4\boldsymbol1_{2\nmid(m-f)}J((m-f)/2,f,-1)\\
 &-4J_{1-m+f}((m-f)/3,f,-1).
\end{align*}
Then $p b_{tm,tn}=I(m,n)+I(n,m)+K(m,n)$.
To check this, take the contribution $5X/(1-X)$ of $W$.
The pairs from $P^2/2$ in order are $YY,CC,YC,YD,DD,CD$,
where $CD$ uses the difference of two cutoffs. For example, in
$CD$ the exponent $i$ of $D$ satisfies
$\ell(2N-M)/3<i<\ell N/2$ and the exponent of $C$ is $\ell N-2i$.
When an endpoint is integral it is a multiple of $p$.
The $Y$ axis interchanges the arguments. For the odd powers of $XY$
the seven terms of $K$ correspond respectively to
$YY,YD,DD,YX,YC,DX,DC$. In $DC$ the exponents of $D,C$
are $\ell f+i,i$, leaving $\ell(m-f)-3i$ odd and positive.
A pair of parallel factors of $P$ orthogonal to the imposed coordinate
constraint would force a zero target coordinate. The constant term of
$W$ contributes only on a ray.

Inserting \eqref{jruleG} and \eqref{cutoffGtwo} cancels the
$\mathfrak c_\ell$ terms. Explicitly, only $2M-N$ or $2N-M$
can give thirds. A positive $2N-M$ from $I(M,N)$ gives
$(5/2)\chi(2N-M)\mathfrak c_\ell$ when $2M>N$.
When both arguments give thirds and $2m>n$, their characters agree,
and the last term of $K$ cancels their sum. For this last term put
$u=2m-n$. If $u$ is odd the even restriction on $i$ gives
$5\chi(u)\mathfrak c_\ell/4$ before multiplication by $-4$.
If $u$ is even the odd restriction gives
$\chi(u)\mathfrak c_\ell-\chi(u/2)\mathfrak c_\ell/4$,
the same expression. For $2m\le n$ there is no nonzero such term.
The coefficient of $\ell B$ in the remaining expression is
$\beta(m,n)$. The calculation also proves \eqref{abValG} in the
interior, including $n=2m$ after adding the constant term of $W$.
Indeed a repeated direction with positive total exponent $L$
divisible by $\ell$ gives
$\sum_{i<L,\ p\nmid i}1/(i(L-i))\equiv-H_2(L)\equiv0\bmod\ell$.
On an axis, the two indices with sum less than $L$ give zero
modulo $\ell$ by reflecting both about $L/2$ in the full square,
using this boundary sum and $H_1(L)\equiv0\bmod\ell$.
This proves \eqref{abValG}.

\subsubsection*{The two mixed terms}
In the diagonal contribution to \eqref{separateG}, a product of
$j$ factors from $P_q$ has indices $i_1,\ldots,i_j$ with
$v_p(i_\nu)<v_p(q)$. For $j>0$ put $t=p^{\min v_p(i_\nu)}$.
Both coordinates remaining for the coefficient of $a,b$ or $d$
are multiples of $t$. The terms in $d$ with $j>0$ vanish modulo $p$, since
$qP_q$ has all coefficients in $p\Zp$. At least one denominator $i_\nu$ has
valuation $v_p(t)$, and each other one has valuation at most
$v_p(q)-1$. Thus by \eqref{abValG}, for $b$ the terms with $j\ge2$
vanish modulo $p$ after including $q^{j-1}/j!$.
For $a$ and $j\ge2$, if the remaining coefficient is on an axis,
the two smallest valuations must coincide whenever all indices
have a nonzero component perpendicular to the axis. In general a
unique minimum must come from a factor parallel to the axis.
We handle this possibility directly. If the axis is horizontal, the
nonparallel indices have vertical coordinates summing to $q$.
There must be at least two of them, since none is divisible by $q$
and the coordinate multipliers are one or two. Their two smallest
valuations coincide. If a parallel index has a smaller valuation,
the bound in \eqref{abValG} at $t$ alone would be insufficient.
For this reason we separate the horizontal factor before expanding.

Indeed $a(X,0)$ depends only on $X$, and every positive $Y$-degree
term of $P_q$ has nonzero vertical coordinate. Write
$P_q=L(X)+U$, with $L(X)=\sum_{q\nmid j} X^j/j$.
For each monomial of $U^j$ reaching vertical degree $q$,
let $t$ now refer to the minimum over these $j$ indices alone.
The other horizontal degree $M$ is divisible by $t$.
For $0\le M\le q$ with $t\mid M$ one has
\begin{equation}\label{axisboundG}
 [X^M]e^{qL(X)}a(X,0)\equiv a_{M,0}\pmod{pt^2}
 \quad\text{if }t\mid q/p .
\end{equation}
To see this, note that
$e^{qL(X)}=(1-X^q)/(1-X)^q$.
For $0\le M\le q$ the product coefficient is therefore the
binomial convolution with $a$. We justify the extra precision
in \eqref{axisboundG} as follows.

Write $t=p^v$. For $h\ge0$ put
$f_h(x)=a_{p^h x,0}/p^{2h}=5H_1(p^{h+1}x)/p^{2h+2}$
for positive $x$, with $f_h(0)=0$. We need the congruence
\[
 f_h(x)\equiv f_h(y)\pmod{p^j}\qquad(x\equiv\pm y\bmod p^j).
\]
Put $\ell=p^{h+1}$. For $x\ge y$ and $x-y$ divisible by $p^j$,
expand $1/(\ell y+i)$ over $1\le i<\ell(x-y)$, $p\nmid i$.
The constant and linear sums are divisible by $\ell^2p^j$
by the bounds for $H_1,H_2$ above. For every $s\ge1$ the sum
$H_s(L)$ over a positive multiple of $p^w$ is divisible by $p^{w-1}$
if $w\ge1$, by splitting into $p$ successive blocks and induction
on $w$. This handles all higher terms. When $x+y$ is divisible by
$p^j$, expand $H_1(\ell(x+y))-H_1(\ell y)$ in the reverse order,
using $1/(\ell(x+y)-i)$ over $1\le i<\ell x$. This gives
$-H_1(\ell x)$ modulo $\ell^2p^j$, and proves the congruence.

The difference on the left of \eqref{axisboundG} is
\[
 q\sum_{1\le i<M}\frac{a_{M-i,0}}i
       \prod_{j=1}^{i-1}(1+q/j).
\]
Here $M\le q$, and $a_{0,0}=0$. Write $w=v_p(q)$.
For $v_p(i)=h<v$ the unweighted summand is
$p^h f_h(M/p^h-i/p^h)/(i/p^h)$.
Its sum over a complete block of length $p^v$ is zero modulo $p^v$
by the congruence for $f_h$, pairing opposite units after division
by $p^h$. More generally its sum up to $i\le j$ is zero modulo
$p^{\min(v,v_p(j))}$ by using blocks of that length in powers of $p$.
The product weight changes between $i=j$ and $i=j+1$ by a multiple
of $p^{w-v_p(j)}$. Summation by parts therefore keeps divisibility by
$p^v$, and the factor $q$ gives \eqref{axisboundG}.
For $v\le h<w$, the single summand including $q$ has valuation at
least $w+2v-h\ge 2v+1$ by \eqref{abValG}. This completes the proof.

It now follows that only $j=2$ from $e^{qU}$ can contribute to the
horizontal part of $a$. Indeed $j<2$ is impossible, and at $j\ge2$
the valuation including $q^{j-2}/j!$ is at least $j-2-v_p(j!)$,
which is positive for $j\ge3$. The same argument applies vertically.
Consequently the diagonal in \eqref{separateG} reduces to
\begin{equation}\label{fourTermsG}
 b_{q,q}/q + d_{q,q}+[q,q](P_q b+P_q^2a/2).
\end{equation}
In $P_q^2a$ each pair must be nonparallel to the axis in question.
For a horizontal remainder the possible pairs are
$YY,YC,YD,CD$. For $YY$ the remainder is $q$ and the term vanishes.
For the others, let $i$ be the exponent of the last listed letter.
The remainders are $q-2i,q-i,3i-q$, respectively. The first two
pairs have $0<i<q/2$, and the third has $q/3<i<q/2$.
Using \eqref{aG}, the respective factors after removal of $-5B/3$
are $8,1,-9$, counting both orders, since $q/i\equiv0\bmod p$.
Symmetry cancels the factor $1/2$. Thus
\[
 [q,q]P_q^2a/2\equiv -15\lfloor q/3\rfloor B\pmod p.
\]

For $b$ the preceding rules give $\beta(1,1)=32/3$.
For clarity, the next table gives the coefficient of $i$ in
$\beta(q-i,q)$ and $\beta(q-2i,q-i)$ on each indicated interval,
with residue classes kept fixed. The unused term is proportional
to $q$. To obtain the table, in each $J(e,z,w)$ replace
$H_2(\ell e)$ by $(2/3-2\nu_v)e$ and $H_3(\ell e)$ by $\nu_v$,
dropping the factors $\ell B$ as in \eqref{jruleG}.
\[
\begin{array}{c|c|rr}
 &\text{range}& i\text{ even}&i\text{ odd}\\\hline
 \beta(q-i,q)&i<q/2&-16/3&11/2\\
 &q/2<i<q&-26/3&13/6\\
 \beta(q-2i,q-i)& i<q/3&-16&-13/2\\
 &q/3<i<q/2&-15&-15
\end{array}
\]
In the first row subtract $3$ in either column if $3\mid q+i$.
For an index with $t=p^{v_p(i)}$ use the table at $q/t,i/t$,
which preserves the stated tests. Since $p\mid q/t$ only the
displayed coefficient remains after division by $i/t$. Twice the sum
of the first two rows less twice the sum of the last two rows gives
the multiplier of $B$ in $[q,q]P_q b$. For $q=6j+1$ the two signed
parts are $-25j,75j$, and for $q=6j+5$ they are
$-25j-56/3,75j+43$. Adding the quadratic contribution gives
\begin{equation}\label{mixedG}
 [q,q](P_q b+P_q^2a/2)\equiv
 \left(\tfrac{10}3(q-1)+2(\chi(q)-1)\right)B\pmod p.
\end{equation}

\subsubsection*{The cubic coefficient}
We prove the following two recurrences in $\Fp$, for positive $m$ coprime to six,
\begin{equation}\label{dRecG}
 d_{m+6,m+6}-d_{m,m}=-20B,\qquad d_{1,1}+d_{5,5}=-20B .
\end{equation}
We give the harmonic reduction and the period calculation explicitly.
Set $N=pm$ and let $k$ run over positive integers prime to $p$.
For $p\nmid x$ put
\[
 h(x)=H_1(x)+\frac1{2x},\quad
 E(x)=H_1(x/2)+\frac{\boldsymbol1_{2\mid x}}x,\quad
 \theta_j(x)=\left\lfloor\frac{x}{jp}\right\rfloor+\frac12,\qquad
 g(x)=h(x)-\frac{\theta_1(x)}x .
\]
Here $h,E$ are extended to negative arguments by periods $p,2p$
respectively. Both are even by reflection. Each $\theta_j$ is odd.
For $r=0,1$ define
\[
 A_r(x)=r h(x)+(-1)^r E(x)/2,\qquad
 B_r(x)=r\theta_1(x)+(-1)^r\theta_2(x).
\]
In these two functions subscripts are taken modulo two and both values
at argument zero are set to zero. Finally put
\begin{align*}
 U(a,t)&=E(t)+h(a)-E(2a-t)
 -\frac{\theta_2(t)+\theta_1(a)-\theta_2(2a-t)}a,\\
 V(k,t,r)&=A_r(t)+A_{k-r}(k)-A_{k-r}(k-t)\\
 &\hspace{8mm}-\frac{B_r(t)+B_{k-r}(k)-B_{k-r}(k-t)}k .
\end{align*}
The entries in the following table are summed with weight $1/k^2$.
Let $S_X$ denote the sum of rows $1$--$5$ and $S_Z$ that of
rows $6$--$9$. A parity restriction on a row applies in addition
to the given interval.
\[
\begin{array}{c|l|l}
 &\text{range}&\text{summand before weighting}\\\hline
1& k<N/2&h(N-2k)+h(N-k)/2+g(N-k)+g(N-2k)/2\\
2& N/3<k<N/2 &-(h(3k-N)+g(N-2k))/2\\
3& k<N/3&-U(N-2k,N-k)/2\\
4& N/2<k<N&-g(N-k)\\
5& N/3<k<N,\ k\text{ odd}&-2g((N-k)/2)\\\hline
6& k<N,\ k\text{ even}&2g(k)\\
7& k<N/3,\ k\text{ even}&-2g(k)\\
8& k<N&-2V(k,\min(k,N-k),k)\\
9& k<N/2&2V(k,\min(k,N-2k),0)
\end{array}
\]
Then
\begin{equation}\label{dTableG}
 d_{m,m}=10(-m B/3+S_X)-4S_Z .
\end{equation}

Here is a derivation of the table. Split $W$ as
$5(1/2+X/(1-X))+5(1/2+Y/(1-Y))-4XY/(1-X^2Y^2)$.
For the first part we impose vertical total $N$, allow horizontal
total below $N$, and give half weight to equality. The other axis
has the same value. For a repeated pair with total $a$ prime to $p$,
\[
 \sum_{\substack{0<i<a\\ p\nmid i(a-i)}}\frac1{i(a-i)}
 =\frac{2g(a)}a \quad\text{in }\Fp .
\]
Indeed $1/(i(a-i))=(1/i+1/(a-i))/a$, and the deleted multiples
on the opposite side remove $\lfloor a/p\rfloor/a$ from $H_1(a)$.
For a pair cut at $i=t/2<a$ with half weight at equality, the sum
of $1/i+1/(a-i)$ over admissible terms is $U(a,t)$.
For the first part use the half-weight sum $E(t)$, and for the
reflected part use $h(a)-1/(2a)-E(2a-t)$.
The numbers of deletions are
$\lfloor t/(2p)\rfloor+\lfloor a/p\rfloor-\lfloor(2a-t)/(2p)\rfloor$.
All arguments here are prime to $p$.
Similarly $V(k,t,r)$ is the sum of $1/i+1/(k-i)$ over
$0<i<t$, $i\equiv r\bmod2$, $p\nmid i(k-i)$,
when $t=k$ or $t\not\equiv r\bmod2$ as used in the table.
In fact the parity-restricted reciprocal sum below $x$
is $A_r(x)-\boldsymbol1_{x\equiv r\bmod2}/(2x)$.
The number of multiples of $p$ of that parity is
$B_r(x)-\boldsymbol1_{r=0}/2$. Apply these to the two ends,
reflecting the second part and using parity $k-r$.
At $t=k$ with $r=0$ or $r\equiv k\bmod2$ the same calculation gives $g(k/2)$ for even $k$
and $g(k)$ for odd $k$.

For the horizontal part, triples containing an $X$ can only
contribute through $XYY$, $XYC$, $XYD$ and $XCD$ since $N$ is odd.
The first gives zero by $H_1(N)=0$ in $\Fp$.
In the others sum the $X$ index up to the remaining horizontal
length with half weight on the boundary. With $k$ the exponent
of the last letter, these give the two $h$ terms of row 1 and
the $h$ term of row 2. The triple $YYY$ gives $-m B/3$.
At $N=p$ the sum of $1/(ijk)$ for $i+j+k=p$ is
$-2\sum_{a=1}^{p-1} H_1(a)/a^2=-2B$, using $a=i+j$.
For the last equality sum $i^{p-2}$ by the Bernoulli polynomial
formula. In the subsequent sum against $a^{-2}$ only the
quadratic coefficient $(p-2)B/2$ contributes.
For $N=pm$ the triples of residues of sum $p$ or $2p$
have $\binom{m+1}2$ or $\binom m2$ lifts. Reflection negates
the second residue sum, and the factor $1/6$ gives the claim.

The remaining triples may be tracked by the following list.
For the repeated triples let $k$ be the exponent of the single letter.
\[
\begin{array}{c|l}
 YYC,YYD & g(N-k),\ g(N-2k)/2\text{ in row 1}\\
 YCC &\text{row 4}\\
 YDD,CDD &-2g((N-k)/2),\ 2g((N-k)/2)\text{ for odd }k<N,\ k<N/3\\
 CCD &g(N-2k)/2\text{ for }N/3<k<N/2\\
 YCD &-g(N-2k)\text{ for }N/3<k<N/2,\ \text{and row 3}
\end{array}
\]
Indeed in $YCD$ take $k$ on $D$. The other indices add to
$N-2k$, and the $C$ index is cut at $(N-k)/2$.
For the odd diagonal part two letters on one side of the diagonal
balance one on the other. By symmetry take the pair from $Y,D$,
with the opposite letter $X$ or $C$ of index $k$.
The cases $YYX,DDC$ give rows 6 and 7, and $YYC,DDX$ cancel.
In $YDX,YDC$ the $D$ index $i$ leaves the horizontal total
$i+k$ or $i+2k$, which must be even and below $N$.
These are rows 8 and 9. This proves \eqref{dTableG}.

\subsubsection*{Evaluating the change over six steps}
Expand each minimum into two intervals and write every interval as
a difference of prefixes $0<k<cN$, $c=1,1/2,1/3$.
Extend these prefix sums to negative $m$ coprime to six by the signed sum
over $cN<k<0$, with a minus sign. The summand is invariant under
$(k,m)\mapsto(-k,-m)$ by the centered definitions.
Thus each extended sum is odd in $m$.

We give exact arithmetic for the change when $m$ increases by six.
Let $\epsilon$ be the parity of $k$. In the next rules,
increments are given as multipliers of $B$. The numerator on each
prefix is a linear combination of $h(ak+bN)$, $E(ak+bN)$,
and $\theta_j(ak+bN)/k$, since a denominator $ak+bN$ reduces
to $ak$ in $\Fp$. For $g((N-k)/2)$ take the harmonic part
with $a=-1/2$ and use $\theta_2(N-k)$ in the other part.
For the harmonic terms the rules for a single parity are
\begin{equation}\label{hshiftG}
 h(ak+bN)\longmapsto 3ca^2,\qquad
 E(ak+bN)\longmapsto 3ca^2
 \begin{cases}1/4&a\epsilon+b\text{ even},\\
               7/4&a\epsilon+b\text{ odd}.\end{cases}
\end{equation}
Indeed in a full interval of length $2p$ each parity runs over
the nonzero residues once after multiples of $p$ are removed.
We have $\sum_{k=1}^{p-1}h(ak)/k^2=a^2 B$ by permutation and
the identity used for $YYY$. For $x$ even, $E(x)=h(x/2)$,
and for odd $x$, with $x/2$ read modulo $p$ in $h$,
$E(x)=2h(x)-h(x/2)+H_1((p+1)/2)$.
This follows by splitting $H_1(x)$ into even and odd indices
and reflecting the odd ones. The constant disappears over a period.

For the floor terms put $u=2a/j$, and define
\[
 \kappa(1)=0,\quad\kappa(2)=2,\quad\kappa(3)=8,\quad
 \kappa(4)=20,\quad\kappa(6)=70,\qquad \kappa(-u)=-\kappa(u).
\]
Set $K=\kappa(u)$ unless $j=2$ and $b-a\epsilon$ is odd,
when $K=\kappa(2u)-\kappa(u)$.
Let $J_0=\nu_{\mathrm{den}(c/2)}/8$ and
$J_1=\nu_{\mathrm{den}(c)}-J_0$, where $\mathrm{den}$ takes
the positive denominator in lowest terms.
Since $m$ is coprime to six, multiplication by $m$ preserves
both denominators. The rule is
\begin{equation}\label{floorshiftG}
 \frac{\theta_j(ak+bN)}k
 \longmapsto
 \frac{3c}{8}(K-2u\epsilon)+\frac{6(ca+b)}j J_\epsilon .
\end{equation}
To check the full period contribution, use
\[
 \sum_{i=1}^{p-1}\frac{\lfloor u i/p\rfloor}{i^3}=\kappa(u)B .
\]
For $u>0$ this follows by summing the tails starting at
$hp/u$, $1\le h<u$, using \eqref{cutoffG} and reflection.
For negative $u$ the constant from the floor has zero sum.
In a period of length $2p$ write $k=2i-\epsilon p$ and add $2p$
when necessary. The shift by a half inside the floor is handled by
$\lfloor x+1/2\rfloor=\lfloor2x\rfloor-\lfloor x\rfloor$.
Adding $2p$ contributes $u$ for $\epsilon=1$, $i<p/2$,
giving the term $-2u\epsilon$. Division by $k^3$ supplies $1/8$.
For the remaining part of the prefix translate $k$ by $6cp$
while changing $m$ by six. The change in the numerator of the
floor is $6p(ca+b)$ and the old sum of reciprocal cubes on this
parity is $J_\epsilon B$ by \eqref{cutoffG} and separation of
even indices. These formulas hold for signed prefixes as well,
by reflection and vanishing over a full period of the inverse cubes.

For $c=1/2$ the added length is $3p$ rather than a multiple of $2p$.
Use the two parity rules together at this cutoff. The combination
there has period $p$ in the harmonic part and a constant increment
over $p$ in the floor numerator. Indeed rows 1, 2 and 4 there
have no parity restrictions. In rows 8 and 9 the coefficient
at the cutoff, divided by two, has harmonic part
\[
 A_{k\bmod2}(N-k)-A_{k\bmod2}(3k-N)
\]
and floor combination, to be subtracted after division by $k$,
\[
 B_{k\bmod2}(N-k)-B_{k\bmod2}(3k-N)-2B_0(2k-N).
\]
The first assertion follows from the two formulas for $E$,
since the two arguments have parity opposite to $k$.
For the second use
$B_r(x)=\theta_2(x+pr)-r/2$ for $r=0,1$.
The increment of the displayed floor combination on
$k\mapsto k+p$ is $-4$ in both parities. Under
$(k,m)\mapsto(k+3p,m+6)$, with $N$ increased by $6p$, it is zero.
Thus a full interval of $2p$ contributes twice one of length $p$,
and the translated prefix has a common drift on both parities.
This justifies the summed rules at $c=1/2$.

For transparency, substitution in \eqref{hshiftG} and
\eqref{floorshiftG} gives the following two rows, with the last
two summands of $S_Z$ combined.
\[
\begin{array}{c|rrrrrrrr}
 \text{row}&1&2&3&4&5&6&7&8+9\\\hline
 h,E&45/2&-13/2&4&-3&-1&6&-2&3\\
 \theta&-15/2&-3/2&3&-6&-4&3/2&-29/2&6
\end{array}
\]
The first five columns sum to zero over both rows, and so do
the last three. Hence $S_X,S_Z$ are unchanged under $m\mapsto m+6$.
Oddness and \eqref{dTableG} now prove both parts of \eqref{dRecG}.

\begin{proof}[Proof of Proposition~\ref{allG61}]
For $q=1$ the two axes contribute $-40B/3$ together, the linear
coefficient of $b$ on the diagonal contributes $32B/3$, and
\eqref{mixedG} is zero. Proposition~\ref{oneG61} gives $-8B$
for the left side of \eqref{separateG}, so $d_{1,1}=-16B/3$.
For $q$ prime to six, \eqref{dRecG} therefore gives
\[
 d_{q,q}=\left(-10q/3-2\chi(q)\right)B .
\]
The change from $q=1$ cancels \eqref{mixedG} exactly.
The axes in \eqref{axesG} and the contribution $b_{q,q}/q$
are independent of the height. Hence \eqref{separateG}
is $-8B$ at every height. Division by six concludes the proof.
\end{proof}

\section{A second proof of the Catalan corrections}\label{altproof}
We return to Propositions~\ref{strongG} and~\ref{harmG}. The following argument does not use the certificate of Section~\ref{oneG} or the increment computation of Section~\ref{heightG61}. Instead we evaluate a cubic coefficient at height one and use a residue operator to compare successive heights. The certificate below has its own ordering of relations and its own target. The two lists of multipliers must be used with their respective systems.
\subsection{A cubic coefficient at the first height}\label{sec:cubtarget}
This subsection supplies the weight-three calculation for the next digit.
Put $\mathfrak b=\mathcal B_{p-3}$ in $\Fp$ and let
$\ell(Z)=\sum_{j=1}^{p-1}Z^j/j$. In the chamber $X=1/V$, $Y=Vy$,
write
\[
 \Pi=\ell(X)+\ell(Y)-\ell(X^2Y)-\ell(XY^2),\qquad
 \omega=5\frac{1-XY}{(1-X)(1-Y)}-4\frac{XY}{1-X^2Y^2}.
\]
\begin{proposition}\label{prop:cubtarget}
For every prime $p>3$,
\begin{equation}\label{eq:cubtarget}
 [X^p Y^p]\Pi^3\omega=-32\mathfrak b\quad\text{in }\Fp .
\end{equation}
\end{proposition}

\paragraph{Reduction to short harmonic intervals.}
Write $h=(p-1)/2$, $m=\lfloor p/3\rfloor$, and
$\langle t\rangle\in\{0,\ldots,p-1\}$ for the representative of a residue.
Put $H_j=\sum_{i=1}^j1/i$ and, for a nonzero residue $t$, use
\[
 l(t)=H_{\langle t\rangle}-1/(2t),\quad K_t=H_{\langle t/2\rangle},
 \qquad T_{ac}=\sum_{0<j<ap/6}\frac{l(cj)}{j^2}
 \quad(1\le a\le3,\ c\mid6).
\]
Here $l(-t)=l(t)$ by reflection. Let $A$ be the sum of coefficients
of $\Pi^3/6$ at $(i,j)$ with $\max(i,j)=p$, and $D$ the sum at
$(i,i)$ for $0<i<p$ even. The coefficient in question is $6(5A-4D)$.
We will use
\begin{align}
 A={}&-\tfrac{13}6\mathfrak b+T_{22}+2T_{32}-T_{12}
  +\tfrac12(T_{11}-T_{21}-2T_{33}+3T_{23}-T_{13}),\label{eq:agrid}\\
 D={}&-7\mathfrak b-T_{12}+\tfrac12 T_{11}+T_{16}-\tfrac12 T_{13}.
 \label{eq:dgrid}
\end{align}
Name the four directions $a,b,c,d$ in the order of the four
terms of $\Pi$, with their signs. Each row includes its image by
$a\leftrightarrow b$, $c\leftrightarrow d$. Except for the first two
rows, sum the indicated entry divided by $r^2$ for $1\le r\le h$.
\[
\begin{array}{c|l}
\text{terms}&\text{contribution to }A\\\hline
 aaa&-2\mathfrak b/3\ \text{in total}\\
 aab&0\\
 aac&H_{2r}\\
 aad&2H_r\\
 acc&-H_{r-1}\\
 add&-2H_{r-1}\\
 abc&H_{r-1}+2H_{2r-1}+1/r\\
 ccd&{\bf1}_{r>m}(H_{r-1}+H_{2r})\\
 acd,\ r\le m&-4H_r\ (r\text{ even}),\quad -4K_r\ (r\text{ odd})\\
 acd,\ r>m&-2H_{2r-1}+2K_{3r}-4/(3r)-2K_r-H_{3r-p-1}
\end{array}
\]
Indeed a pair on one ray with total $s<p$ contributes
$H_{s-1}/s$ after the symmetry factor $1/2$, by partial fractions.
For $s=p$ the pair gives zero, since $\sum_{i<p,\,i>0}i^{-2}=0$.
For three terms of total $p$ the ordered sum is
$-2\sum_{i<j<p}1/(ij^2)=-2\mathfrak b$, with positive indices.
The last evaluation follows by summing $i^{p-2}$ up to $j-1$
by the Bernoulli polynomial formula and then multiplying by $j^{p-3}$.
Only degree two of the inner polynomial contributes, with coefficient
$-\mathfrak b$. The difference cancels the constant, so no denominator $p$ remains.
For $aac,aad$ the pair totals are $p-2r,p-r$, respectively.
For $acc,add$ the singleton indices are $p-2r,p-r$.
For $abc$, fixing the $c$ index at $r$ leaves positive indices at
most $p-2r,p-r$ with one bound attained. Subtract the double count
at their corner. In $ccd$ the two totals $(c,d)$ are $(r,p-2r)$
or $(p-2r,r)$ with $3r>p$. These observations give the first
eight rows, using $H_{p-s}=H_{s-1}$.

For $acd$ write $j,r$ for the indices of $c,d$. First let the
horizontal exponent be $p$. The $a$ index is $p-2j-r$, and
$1\le j\le M=\min(\lfloor(p-1-r)/2\rfloor,p-2r)$.
The contribution, including its reflection, times $r^2$ is
\[
 -2\sum_{j=1}^M(1/j-1/(j+r/2)).
\]
If $3r>p$, the vertical exponent can equal $p$ with the horizontal
one strictly smaller, adding $-H_{3r-p-1}$. For $3r<p$ and
$r$ even, use $M=h-r/2$ and
$H_{h-r/2}=H_h+2H_r-H_{r/2}$ by reflecting the last $r/2$
indices about $p/2$. For odd $r$ the shifted upper end is $p-1$
and $H_M=K_r$. For $3r>p$ the shifted upper end represents
$-3r/2$ and its harmonic sum is $K_{3r}-2/(3r)$.
This proves the last two rows.

For $D$ a positive and a negative direction mean signs of the
difference of the two exponents. Group the two positive indices
$i,j$ against the negative index $s=i+j$ and include the opposite
configuration. With $u=XY$ and $X$ as second coordinate the
diagonal series has terms
\[
 \frac{u^s(1-u^i)(1-u^j)(1-u^s)}{ijs}.
\]
Both positive and negative rays have indices less than $p$ here.
The terms $u^s-u^{3s}$ give
$2\sum_{s<p,\,2\mid s}H_{s-1}/s^2-
2\sum_{s\le m,\,2\mid s}H_{s-1}/s^2$.
The two middle pairs give
\[
 -2\sum_{\substack{j<p\\2\mid j}}\sum_{i=1}^{h-j/2}\frac1{ij(i+j)}
 +2\sum_{\substack{i\le m\\2\mid i}}\sum_{j=1}^{h-3i/2}\frac1{ij(i+j)}.
\]
Indeed in the first sum $s+i=2i+j$ is even, and in the second
$2s+i$ is even. Subtracting harmonic intervals and using
$H_{h-j/2}=H_{h+j/2}$ gives
\[
 D=-2\sum_{\substack{r<p\\2\mid r}}\frac1{r^3}
 +2\sum_{\substack{r\le m\\2\mid r}}
 \frac{1/r-H_{h-r/2}+H_{h-3r/2}}{r^2}.
\]

For clarity, the table for $A$, after the first two rows, has combined
numerator
\[
 \begin{cases}
 3l(2r)+11/(4r)-4H_r &r\le m,\ 2\mid r,\\
 3l(2r)+11/(4r)-4K_r &r\le m,\ 2\nmid r,\\
 2l(2r)+l(r)-l(3r)+2l(3r/2)-2l(r/2)+1/(2r)&r>m .
 \end{cases}
\]
For $r\le m$ the odd $r$ correspond by $j=(p-r)/2$ to
$p/3<j<p/2$. For $m<r\le h$, $j=r/2$ on even $r$ and
$j=(p-r)/2$ on odd $r$ jointly give $p/6<j<p/3$ once each.
In $D$ substitute $r=2j$ and
$H_{h-j}=H_h+2H_{2j}-H_j$.
The sums of inverse cubes up to $\lfloor p/e\rfloor$ for
$e=2,3,6$ are $-2,-4,-30$ times $\mathfrak b$.
Indeed sum the powers $k^{p-4}$ by the Bernoulli polynomial
formula, using reflection and the multiplication formulas at
two and three. In detail,
$\mathcal B_{p-3}(a/6)=t_a\mathfrak b$ for
\[
 (t_0,t_1,t_2,t_3,t_4,t_5)=(1,91,13,7,13,91)
\]
by doubling and tripling the generating function.
Thus the sum is $(1-t_{6/e})\mathfrak b/3$.
These substitutions give \eqref{eq:agrid} and \eqref{eq:dgrid}.

\paragraph{A fixed linear calculation in weight three.}
We specify the entire calculation to make the finite certificate
independent of any search for relations. Give an index $i$ in
$1,\ldots,p-1$ colour $a$ when $i\equiv pa\bmod6$. All colours are
in $\mathbb Z/6$. Write $L_a,R_a,Z_a$ for sums of inverse first,
second and third powers of that colour. Use $X_{ab},Y_{ab},U_{abc}$
for strictly increasing sums on those colours with exponent lists
$(1,2),(2,1),(1,1,1)$. These are local symbols.
By reflection and sorting equal indices, put
\begin{align*}
 Z_a&=(t_a-t_{1-a})\mathfrak b/648,\qquad
 Y_{ab}=-X_{1-b,1-a},\\
 P_{ab}&=L_aR_b=X_{ab}-X_{1-a,1-b}+[a=b]Z_a,\\
 Q_{abc}&=L_a\sum_{\substack{i<j\\{\rm colours}\ b,c}}1/(ij)\\
 &=U_{abc}+U_{bac}+U_{bca}+[a=b]Y_{bc}+[a=c]X_{bc}.
\end{align*}
For $Z_a$ sum the powers along a progression of step six. Its first
positive index divided by six has Bernoulli value $t_a\mathfrak b$,
since $p\equiv\pm1\bmod6$. The first index beyond $p-1$ gives
$t_{1-a}\mathfrak b$. This gives the stated factor
$6^{-3}/(p-3)$. Also
\begin{equation}\label{eq:trade}
 T_{mc}=\frac{216}{c}
 \sum_{i=0}^{m-1}\ \sum_{a=0,6/c,\ldots,6-6/c}
 \left(X_{a-i,-i}+[a=0]Z_{-i}/2+\sum_{j=0}^{i-1}P_{a-j,-i}\right).
\end{equation}
Indeed in a term $l(cn)/n^2$ replace $n$ by $6n$ and the inner
index $k$ by $(6/c)k$, so the order of comparison is preserved.
The inner sum may extend to $cn$ with its endpoint at half weight,
omitting multiples of $p$ by periodicity. Split both intervals into
blocks of length $p$. An earlier inner block gives a product
and the same block gives the ordered sum and half endpoint.

Write $\Delta V=V_0+V_3-2V_0-2V_5$ for a colour family.
The following expressions vanish for all free colours, with
$\Delta$ on the first index:
\begin{align*}
 &\sum_{a,b} X_{ab}-\mathfrak b,\quad
 X_{a,1-b}-X_{a,a+b}-X_{b,a+b}+X_{1-a-b,1-b},\\
 &P_{ab}+P_{1-a,b},\qquad\sum_bP_{ab},\qquad\Delta P_{\bullet b},\\
 &\sum_{a,b\in\{0,3\}}X_{ab}-8(X_{00}+X_{55}+P_{05}),\\
 &U_{abc}+U_{1-c,1-b,1-a},\\
 &U_{b,b+c,1-a}+U_{a,a+b,a+b+c}
    +U_{b,a+b,a+b+c}+U_{b,b+c,a+b+c},\\
 &Q_{abc}+Q_{1-a,b,c},\quad Q_{c,a,1-b}+Q_{c,a,a+b}+Q_{c,b,a+b},
 \quad \Delta Q_{\bullet bc}.
\end{align*}
The first sum was evaluated above. In the second use $i=x$, $j=p-y$
and split $1/(xy^2)$ as
$1/(y^2(x+y))+(1/x+1/y)/(x+y)^2$.
Reflection gives $L_{1-a}=-L_a$ and $\sum_bR_b=0$ by the power sum.
For the two distribution identities, doubling sends multiples of three
to multiples of six below $2p$, whose two blocks after reduction
have colours $0,5$. Thus $\Delta L=0$, and in an ordered pair
the different blocks give $P_{05}$. For the four triples use
$(x,x+y,p-z)$ of colours $(b,b+c,1-a)$, so that $x+y+z<p$.
After inversion of the last index use
\[
 \frac1{x(x+y)z}=
 \frac{1/(x(x+y))+(1/x+1/z)/(x+z)}{x+y+z}.
\]
The relation with three $Q$ terms follows by multiplying by $L_c$
the analogous two-index identity for weights $(1,1)$, using
$1/(xy)=(1/x+1/y)/(x+y)$ and the sign at $p-y$.

\paragraph{Two reflection relations.}
Work in $\Fp[\zeta]/(\zeta^2-\zeta+1)$ and set $\xi=\zeta^p$.
We always take the coefficient of $1$ in the basis $1,\xi$, even
when the quadratic algebra splits. For $H_{uv}(z)=
\sum_{1\le i<j<p}z^j/(i^u j^v)$, one has
\[
 H_{12}(1-z)=\mathfrak b+H_{21}(z).
\]
In fact $H_{11}'(z)=\ell(z)/(1-z)$ by a geometric sum
and $H_{11}(1)=0$ by the ordinary product.
Thus $H_{11}(1-z)=-\sum_{j=1}^{p-1}z^j/j^2$ since
$\ell(1-z)=\ell(z)$ by differentiation and evaluation at zero.
Another differentiation proves the claim, with the constant supplied
by the first sum above. The degrees are less than $p$.
Evaluation at $z=\zeta$ gives the first additional row by extracting
the coefficient of $1$ in
\[
 \sum_{a,b}\big((\xi^{-b}-1)X_{ab}-\xi^b Y_{ab}\big).
\]

For the last row let $I_\varnothing=1$. For letters $r$ in
$\{0,1,\zeta,\zeta^{-1}\}$ define $I_{rw}=\mathcal I_r I_w$
where the constant at zero of $\mathcal I_r f$ is zero and
\[
 (\mathcal I_r f)'(z)=
 \begin{cases}
 (f(z)-f(0))/z,&r=0,\\
 (f(z)-(z/r)^{p-1}f(r))/(z-r),&r\ne0.
 \end{cases}
\]
The right side is a polynomial of degree at most $p-2$.
To express $I_{rw}(1-z)$, start with $I_{rw}(1)$ and add
$\mathcal I_{1-r}(I_w(1-z))$. When $r\ne0$ add also
\[
 r^{-p}I_w(r)(I_{1}(z)-I_{1-r}(z)).
\]
This rule follows by differentiating. For $s=1-r\ne0$, $r\ne0$
the extra derivative follows from
\[
 (z-s)(I_1'-I_s')=r^p(z/s)^{p-1}-r(1-z)^{p-1}.
\]
When $r=1$ use $I_0=0$ and
$z I_1'=1-(1-z)^{p-1}$.
For $r=0$ we use the rule only for a nonempty tail $w$, so
$I_w(0)=0$ and the defining quotient gives the rule directly.

Apply the rule recursively to the word $(0,\zeta,\zeta)$,
evaluate at $z=\zeta$ and subtract $I_{0,\zeta,\zeta}(\zeta^{-1})$.
Take the coefficient of $1$. For an explicit expansion, a nonzero
letter $r$ on a monomial $z^i$ gives
$-\sum_{j=i+1}^{p-1} r^{i-j}z^j/j$. A zero letter divides
a positive-degree monomial by its degree, killing constants.
Thus all phases are determined by the colours, and products in this
row are precisely of the types evaluated by $P,Q$.
This gives the second additional row.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:cubtarget}]
We give a reproducible rational identity check. Use as coordinates,
in lexicographic order within each group, $X_{ab},\mathfrak b,U_{abc}$
for $a,b,c=0,\ldots,5$. Make a column from each vanishing expression
above, with the following order.
\begin{enumerate}
\item The total $X$ sum minus $\mathfrak b$. For each pair take the
two-index split, then the reflection of $P$. For each colour take
the row sum of $P$, then, in a separate loop, the six distributions
$\Delta P$. Append the pair distribution identity.
\item For each triple take the reversal of $U$, its four-term split,
then the two three-index relations for $Q$ in the order displayed
before its distribution. Next add the distributions $\Delta Q$ in
pair order.
\item Append the two reflection rows just proved. Finally append the
target $-5A+4D-16\mathfrak b/3$ by \eqref{eq:agrid},
\eqref{eq:dgrid} and \eqref{eq:trade}.
\end{enumerate}
The matrix has $253$ rows and $989$ columns. Here is the elimination
algorithm, with one-based indexing.
\begin{verbatim}
r = 0
for j = 1,...,988:
    find the first i > r with M[i,j] nonzero
    if none exists: continue
    r = r+1; exchange rows i,r
    divide row r by M[r,j]
    for every i != r: subtract M[i,j] times row r from row i
    record pivot j at r
\end{verbatim}
The pivot count is $238$. Column $989$ is zero below row $238$.
Its $237$ nonzero entries have denominators in $\{1,2,3,6,9,18\}$.
The script \texttt{grid\_cubic.py} also multiplies these entries by
the corresponding original pivot columns and verifies their sum
against the last column in every coordinate. Only the resulting
rational identity is reduced modulo $p$. This avoids any assumption
on the ranks after reduction. It proves \eqref{eq:cubtarget}.
\end{proof}

\subsection{Propagation of the Bernoulli correction}\label{sec:propagate}

\begin{proposition}\label{propagateG}
For $p>3$ prime and $r\ge1$,
\[
 p^{-3r}\sum_{k=p^{r-1}}^{p^r-1}G(k)
 \equiv-\frac43\mathcal B_{p-3}\pmod p.
\]
\end{proposition}

We use Proposition~\ref{prop:cubtarget} to fix a constant common to all heights.
We return to the coordinates, differential
forms and indices of Section~\ref{cubic61}, so $B$ again denotes
the logarithmic two-form and $W$ below will be a new function. Write
$\mathfrak b=\mathcal B_{p-3}$, $\omega=\Omega/B$ and
$\chi(m)=(\frac m3)$. None of the calculations divide by
$\mathfrak b$.

\subsubsection*{The normalized residue}
For a power $q$ of $p$ let $\mathcal C_q$ keep the coefficients
whose two indices are divisible by $q$ and divide both indices by $q$.
It acts on forms in the basis of logarithmic differentials by acting
on their coefficients. In Lemma~\ref{criterionG} this amounts to
taking the $(0,0)$ component. Thus the operation is independent
of the choice of Laurent expansion in monomial coordinates. Put
$A^{[q]}=A(V^q,y^q)$ and $\rho(A)=\operatorname{Res}(AB)$ at
$V=1$ followed by $y=0$. We use
\[
 \rho(A^{[q]}D)=\rho(A\mathcal C_qD).
\]
Indeed the $y$-residue kills nonzero residue classes of the second
index. After adjoining the $q$th roots of unity, multiplication of
$V$ by any such root $\xi$ fixes this residue functional. On writing
$V-1=z$ this follows by expanding the translation
$z\mapsto \xi z+\xi-1$ in powers of the topologically nilpotent
constant $\xi-1$. Only the exponent $-1$ in a differential contributes.
Hence nonzero classes of the first index also contribute zero.
On the remaining class the formula follows from the pullback
calculation of \eqref{trace61} with the second centre zero.

Set $s=1-t$, $H(s)=\lambda(1-s)\wedge\gamma(1-s)/B$ and
\[
 F_q=q^{-1}\mathcal C_q(E/B),\qquad
 W=\mathcal C_p\left(P\int_0^1 sH(s)\,ds\right).
\]
The first function is integral by the proof of
Proposition~\ref{strongG}. Below we prove that $F_q\equiv F_*$ modulo
$p$ for every $q=p^a$, $a\ge1$. Write $A(D,d)=\rho(R^d D)$.
With $Q=p^r$, the exact integral preceding \eqref{secondG} yields
\begin{equation}\label{eq:normalizedlift}
 -\frac6{Q^3}\sum_{k=Q/p}^{Q-1}G(k)
 \equiv A(F_*,1)+A(W,Q/p)+\sum_{j=1}^{r-1} A(PF_*,p^j)
 \pmod p.
\end{equation}
To verify this, express the exponential factor as
$(R^{[p]})^{Q/p}\exp(QsP)$. After division by $Q$ the linear term
gives $A(W,Q/p)$. In the constant term first apply $\mathcal C_p$.
At each subsequent stage, with $d=Q/p^a>1$, expand
$R^d=(R^{[p]})^{d/p}\exp(dP)$ in
$d^{-1}\rho(R^dF_{p^a})$. The constant term passes to the next stage,
the linear term is congruent to $A(PF_*,d)$, and higher terms vanish
modulo $p$. The final constant term is $A(F_Q,1)$.

For the initial integral the terms of degree $j\ge2$ in the exponential
have valuation at least
$(j-1)r-v_p(j!)-\lfloor\log_p(j+3)\rfloor$. This is positive for
$j\ge3$ (check $j=3,4$ separately, then use the bounds preceding
Lemma~\ref{criterionG}). For $j=2$ the only exception is $p=5,r=1$.
Write $\gamma(1-s)=\gamma(1)+s\gamma'$ with
$\gamma'=\sum a_{ij}J_i\,dP_j$. Then
$d\gamma'=P\,d\beta-dP\wedge\beta$.
The exceptional term involves $\mathcal C_p(P^2dP\wedge\gamma')$.
Modulo $p$, $\mathcal C_p$ annihilates exact two-forms, by coefficient
extraction. Two integrations by parts give
\[
 \mathcal C_p(P^2dP\wedge\gamma')
 =-\tfrac13\mathcal C_p(P^3d\gamma')
 =-\tfrac5{12}\mathcal C_p(P^4d\beta)=0
 \quad(p=5).
\]

\subsubsection*{An extraction with three indices}
We give the arithmetic for $F_*$ and the part of $W$ involving
three unit exponents. For $e=2,3$ let
$H_e(x)=\sum_{0<u<qx,\ p\nmid u}u^{-e}$. Put $D=H_2(1/3)$.
For $x=i/6$, $0\le i\le6$, the following table means that
$H_2(x)\equiv aD+bq\mathfrak b\bmod pq$ and
$H_3(x)\equiv g\mathfrak b\bmod p$.
\begin{equation}\label{tab:thirdlift}
\begin{array}{c|rrrrrrr}
 i&0&1&2&3&4&5&6\\ \hline
 a&0&5&1&0&-1&-5&0\\
 b&0&-13/3&0&7/3&26/3&65&2/3\\
 g&0&-30&-4&-2&-4&-30&0
\end{array}
\end{equation}
For the last row remove complete periods of length $p$ and use
$\sum_{u=1}^l u^{p-4}=(\mathcal B_{p-3}(l+1)-\mathfrak b)/(p-3)$.
The relevant fractions are $1/2,1/3,1/6$ and their complements.
Reflection and the distribution identity for Bernoulli polynomials
give values $7,13,91$ times $\mathfrak b$, respectively.
These identities follow by substituting in the generating function.
For $H_2(1)$ the case $q=p$ is the harmonic congruence used in
Proposition~\ref{harmG}. Passing from $q$ to $pq$ by the $p$ translates
of length $q$ multiplies the sum by $p$ modulo $p^2q$.
Indeed the linear correction contains $q\sum_{j<p}j$ times a full
inverse cube sum, and the quadratic one contains
$q^2\sum_{j<p}j^2$. Terms of higher degree already suffice in valuation.
Reflection gives
$H_2(x)+H_2(1-x)\equiv H_2(1)-2qH_3(x)$.
Finally write the odd terms below $q/3$ as $2v-q$ to obtain
\[
 4D\equiv H_2(1/6)+H_2(2/3)-H_2(1/2)
       +q\big(H_3(2/3)-H_3(1/2)\big)\pmod{pq}.
\]
This proves the table.

Here and below an interval uses the difference of endpoint values.
For a triple $I=(i,j,k)$ with pairwise independent vectors put
$d=(D_{jk},D_{ki},D_{ij})$, indexed in the order of $I$.
Subdivide $0<x<1$ at every interior point where some $d_hx$ is
integral. On each open interval use
\[
 f_h=\lfloor d_hx\rfloor,\qquad
 N_I=\prod_{h\in I}\frac{U_h^{-f_h}}{1-U_h}.
\]
If $-$ occurs with odd $d_-$, replace each endpoint $H_e(x)$
by $2^{1-e}H_e(x/2)-H_e(x)$ before differencing. In that case all
needed endpoints are still in the table. Denote the resulting interval
entries by $(a,b,g)$. Indeed the three exponents reduced modulo $q$
are exactly $d_hu-q f_h$, where $x=u/q$ and $1\le u<q$ is a unit.
The sign from $-y$ is contained in $N_I$ apart from the indicated
factor $(-1)^u$ when $d_-$ is odd. Further multiples of $q$ give
three geometric series. In particular an exponent
$d_hu+q(l-f_h)$ in a squared denominator contributes, after multiplying
by $d_h^2$,
\[
 u^{-2}+\frac{2q(f_h-l)}{d_hu^3}\pmod{pq}.
\]
Summing $l\ge0$ in the corresponding geometric series replaces $l$
by $U_h/(1-U_h)$ relative to that series.

For each unordered triple with nonzero factor, the three ratios
$K_{i;jk}/D_{jk}^2$ agree, by the definitions above \eqref{tripleG}.
Denote their common value by $A_I$. The contribution to
$\mathcal C_q(E/B)$ for this interval is therefore
\begin{equation}\label{eq:trireduce}
 -A_I N_I\left(aD+q\mathfrak b\left[
 b+\frac{2g}{3}\sum_{h\in I}\frac{f_h-U_h/(1-U_h)}{d_h}
 \right]\right)\pmod{pq}.
\end{equation}
For repeated indices $i\in\{j,k\}$ let $h$ be the other one.
The contribution is
\[
 -q\mathfrak b\,\frac{K_{i;jk}}3
       \frac{U_iU_h}{(1-U_i)^2(1-U_h)} .
\]
Here the nonzero residues of the two parallel exponents are
$u,q-u$ and the independent exponent is a positive multiple of $q$.
Use $\int_0^1 s\,ds=1/2$ and the full-period values of $H_2,H_3$.
The coefficient of $D$ in \eqref{eq:trireduce} sums to zero
identically, as can be checked by multiplying by
$\prod_h(1-U_h)$ and collecting the monomials. This is also checked
in \texttt{verify\_lift.py}. Denote by $F_*$ the sum of the remaining
terms after removing the factor $q$. This proves the asserted
independence of $q$.

\subsubsection*{Separating the cubic logarithm}
Modulo $p$ we have $\lambda(1)=\lambda(0)^{[p]}$ on coefficients.
Put $\lambda_0=\lambda(0)$. Then
\begin{equation}\label{eq:Wthree}
 W=\frac{\lambda_0\wedge\mathcal C_p(P^2\beta+2P\gamma')}{6B}
       -\frac16\mathcal C_p(P^3\omega).
\end{equation}
Indeed $\mathcal C_p(P\gamma(1))=0$. Terms with two independent
unit exponents cannot contribute, and in the parallel case the sum
is proportional to $H_3(1)=0$ modulo $p$.
In the coefficient of $s^2$ in $sPH(s)$ replace
$P\,dP\wedge\gamma(1)$ under extraction by $-P^2d\gamma(1)/2$.
In degree three replace $P\,dP\wedge\gamma'$ by $-2P^3 d\beta/3$
in the same way. Using
$d\gamma(1)=P\Omega(1)-\lambda(1)\wedge\beta$ and
$\Omega(1)+d\beta=\Omega$ gives \eqref{eq:Wthree}.

For the one-form under extraction in \eqref{eq:Wthree}, sum over
ordered triples and their intervals as above. Each term is
\[
 -\mathfrak b\,N_I g c_i\left(
 \frac{c_j\tau_k}{d_i d_j d_k}
 +\frac{2a_{jk} b_k}{d_i d_j^2}\right).
\]
This follows from $P_i,J_j,dP_k$ with respective unit coefficients
$-1/u_i,-1/u_j^2,-b_k$. With precisely two parallel directions
a unit on the remaining direction is impossible. For three parallel
directions the only nonzero terms add
$2\mathfrak b\sum_i c_i^2\tau_i U_i/(1-U_i)^2$.
In fact $\mathcal C_p(P_i^3)=2\mathfrak b U_i/(1-U_i)^2$.
For the latter identity the positive unit triples with sum $p$
give $\sum 1/(abc)\equiv-2\sum_{j<p}H_{j-1}^{(1)}/j^2
\equiv-2\mathfrak b$. The last equality follows by summing
$j^{p-3}\sum_{h<j}h^{p-2}$ over $j$, where the Faulhaber polynomial
contributes only the term of degree two. Reflection gives the opposite
sum at $2p$, and each $P_i$ has a minus sign.

Define $T$ by subtracting from the first term of \eqref{eq:Wthree}
the expression
$\omega\sum_i c_i^3\mathcal C_p(P_i^3)/6$.
This removes the pure cubes from the second term as well when writing
$W$ as $T$ plus the remaining mixed terms. Indeed
$\mathcal C_p(P_i^3 l_j)=l_j\mathcal C_p(P_i^3)$ for independent
directions by extraction, and for $i=j$ use
$\mathcal C_p(P_i^3 dP_i)=0$.

\subsubsection*{The diagonal of the cubic expression}
Take $X=1/V,\ Y=Vy$. For a function $L$ regular in the chamber
$|y|\ll1/|V|\ll1$ in the sense of formal expansions, write
$\Delta L=\sum_{m\ge0}[X^mY^m]L\,y^m$. This is the constant term
in $V$ there. We prove
\begin{equation}\label{eq:cubdiag}
 [y^m]\Delta\left(-\mathcal C_p(P^3\omega)/6\right)
 =\mathfrak b\left(\frac{10}3+6\,\boldsymbol{1}_{3\mid m}
       -\frac{65}3\,\boldsymbol{1}_{2\mid m}\right)m+c_p\chi(m)
\end{equation}
for $m\ge1$ in $\Fp$, with a single scalar $c_p$ to be determined
by Proposition~\ref{prop:cubtarget}.

Write $L(Z)=\sum_{p\nmid a,\ a>0}Z^a/a$ in characteristic $p$.
Reversal of the finite numerator over $1-Z^p$ gives $L(1/Z)=L(Z)$.
In the chosen chamber
\[
 P=L(X)+L(Y)-L(X^2Y)-L(XY^2),\quad
 \omega=5+5\frac X{1-X}+5\frac Y{1-Y}-\frac{4y}{1-y^2}.
\]
To compute $\Delta$ take the sum of the residues against $dV/V$
at the poles $V=1,y$, called the inner poles. The other two poles
are $V=1/y,1/y^2$. There is no term at zero or infinity since
$P^3\omega$ vanishes at both, and this persists under extraction by
expanding there. The same reasoning justifies the residue rule by
partial fractions. Inverting both $V$ and $y$ preserves $P$ and
negates $\omega$. Inversion maps the inner set $\{1,y\}$
onto the inner set $\{1,1/y\}$ at the new parameter.
The sign of $dV/V$ cancels the sign of $\omega$, so the sum of
the inner residues is invariant under $y\mapsto1/y$.
Away from zero and infinity the only possible poles in $y$ come
from collisions of inner and outer poles, or the two vertical factors.
They are $1,-1$ and the primitive cube roots. At zero the diagonal
has zero constant term, so it also vanishes at infinity.

We next determine the double poles by a finite rational calculation.
The complete arithmetic is specified here to make the calculation
independent of a prime bound. Use four monomials $Z_i$ with
exponent vectors $v_i$ in $(V,y)$ chosen in the indicated order
with repetitions. For the first three, choose from the first four
entries of the table, and for the fourth from the last four.
\[
\begin{array}{c|rrrr|rrrr}
 Z&X&Y&X^2Y&XY^2&X&Y&y&-y\\ \hline
 v&(-1,0)&(1,1)&(-1,1)&(1,2)&(-1,0)&(1,1)&(0,1)&(0,1)\\
 w&1&1&-1&-1&5&5&-2&2
\end{array}
\]
The scalar factor is $-\prod_i w_i/6$.
For the fourth index use $Z_4/(1-Z_4)$. Treat the constant $5$
separately. For a fixed tuple the denominator after extraction is
$\prod_i(1-Z_i)$, and the numerator is
\[
 \sum_{\substack{1\le u_1,u_2,u_3<p,\ 1\le u_4\le p\\
                 \sum v_i u_i\equiv0\bmod p}}
 \frac{\prod_i Z_i^{u_i/p}}{u_1u_2u_3}.
\]
Here the exponents of $V,y$ in the product are integers and a
negative sign is raised to $u_i$, since $p$ is odd. These formulas
follow by splitting all four series into residue classes.

At a possible collision $(V_0,y_0)$ call an index active if
$Z_i(V_0,y_0)=1$. At a point where every index is active the numerator
vanishes by negating all residues. The same applies to the three
factors for the constant $5$. Thus the total order of the poles
in the two local parameters is at most three, and the sum of inner
residues has at most a double pole. Explicitly, put
$y=y_0(1+t)$ and $V=V_0(1+tx)$. Each active denominator has first
term $-t(v_{i1}x+v_{i2})$, while $dV/V=t\,dx/(1+tx)$ at fixed $t$.
Different inner and outer branches have distinct directions since
$p>3$. Taking residues at the limiting inner poles therefore gives
the coefficient of $t^{-2}$ from the homogeneous term of order
$-3$. This follows also by expanding each factor in $t$ on the
Laurent annulus around its limiting pole, where the shift of the
pole is divisible by $t$. If all active nonvertical branches are
inner, the degree $-3$ term has zero total residue by decay at
infinity, as at most one factor is vertical.

For each index define
\[
 Z_h^\circ=\sum_{\substack{u\in\Fp^4,\ \sum_i v_i u_i=0\\
                    u_h=1,\ u_1u_2u_3\ne0}}\frac1{u_1u_2u_3}.
\]
For all four active indices the linear numerator, after removing
the factor $t$, is
\begin{equation}\label{eq:fouractive}
 -\frac{\mathfrak b}{3}\sum_{h=1}^4 Z_h^\circ(v_{h1}x+v_{h2}).
\end{equation}
To check this, the exponent vector in the numerator is
$\sum_i v_i u_i/p$. Replace each $u_i$ by its Teichm\"uller lift
$[u_i]$ and the denominators by the corresponding lifts. The new
sum of vectors weighted by the three inverse lifts vanishes exactly,
by homogeneity of degree $-2$ under simultaneous multiplication
by Teichm\"uller units. Each lifted vector sum before division is a
multiple of $p$, so the replacement of denominators introduces
no error modulo $p$ after division. For a nonzero residue the
difference $([u]-u)/p$ is $u q_p(u)$ modulo $p$, with
$q_p(u)=(u^{p-1}-1)/p$. At $u_4=p$ the additional constant correction
sums to zero by negation. Scaling the tuples with $u_h\ne0$ by
$u_h^{-1}$ gives \eqref{eq:fouractive} since
\[
 \sum_{a=1}^{p-1}\frac{q_p(a)}{a^2}
 =\frac1p\left(\sum_{a=1}^{p-1}a^{p-3}-H_2(1)\right)
 \equiv\mathfrak b/3\pmod p
\]
with $q=p$ in \eqref{tab:thirdlift}. The power sum is
$p\mathfrak b$ modulo $p^2$ by Faulhaber's formula.

With just three active indices let $h$ be inactive,
$\xi=Z_h(V_0,y_0)$ and $e$ its order. The constant numerator
divided by $1-\xi$ equals $\mathfrak b Z_h^\circ t_e$ where
\[
 t_2=-1/4,\qquad t_3=-4/27,\qquad t_6=1/9.
\]
Indeed the terms with $u_h=0$ cancel, and the other terms give
$Z_h^\circ\sum_{a=1}^{p-1}\eta^a/a^3$ before division, with
$\eta^p=\xi$. Reversing the sum shows that the ratio by
$1-\xi$ is unchanged by inversion of $\eta$. Add the sums for
$\eta$ and $\eta^{-1}$. The weights $\eta^a+\eta^{-a}$ for
orders $2,3,6$ are, respectively,
$4\boldsymbol{1}_{2\mid a}-2$, $3\boldsymbol{1}_{3\mid a}-1$ and
$1-2\boldsymbol{1}_{2\mid a}-3\boldsymbol{1}_{3\mid a}
+6\boldsymbol{1}_{6\mid a}$. Use \eqref{tab:thirdlift} and divide by
$2-\xi-\xi^{-1}$. This proves the three displayed values.

For clarity, the rational sums $Z_h^\circ$ can be evaluated without
selecting $p$. Only tuples of rank two are needed, since a
contributing collision requires both signs of the first coordinate.
After fixing $u_h=1$, solve for two independent remaining columns by
determinants with the last variable free. If this is impossible the
system is inconsistent. If any of the first three linear expressions
vanishes identically, use zero. Otherwise take the reciprocal of
their product as a rational function of the free variable. Sum over
its domain by taking the negative of the sum of its constant Laurent
coefficients at the distinct finite poles. Indeed each partial
fraction of order one through three sums to zero away from its
own pole. The constant function also sums to zero over the whole
field, and is needed only when all three expressions are constant.
All distinct roots remain distinct modulo $p$ since coincidences
are tested by the two-column minors of the same system, which have
absolute value at most three.

The resulting coefficients of $t^{-2}$, with common factor
$\mathfrak b$ understood, are as follows.
\[
\begin{array}{c|rrrr|r}
 y_0\backslash Z_4&X&Y&y&-y&\text{total}\\ \hline
 1&-155/36&-155/36&16/9&4/3&-11/2\\
 y_0^2+y_0+1=0&-5/9&-5/9&16/9&4/3&2\\
 -1&-65/12&-65/12&0&0&-65/6
\end{array}
\]
To reproduce each entry, for the $4^3$ ordered choices take
each distinct inner point $V_0=1,y_0$ occurring in the tuple.
Divide the numerator in \eqref{eq:fouractive}, or the constant
$\mathfrak b Z_h^\circ t_e$, by
$\prod_{\rm active}(-v_{i1}x-v_{i2})$. Sum its residues against $dx$
at the distinct active inner directions $x=v_{i2}$ with $v_{i1}=-1$,
and multiply by $-\prod_iw_i/6$. Terms with fewer than three active
indices are zero. This rational calculation is implemented in
\texttt{verify\_lift.py}.

For each pole $y_0$ subtract its double coefficient times
$(y/y_0)/(1-y/y_0)^2$. The resulting function is invariant under
inversion, has no pole at the two fixed points of inversion, and
has at most simple poles at the two primitive cube roots. It vanishes
at zero and infinity, hence equals a scalar times $y/(1+y+y^2)$.
Call this scalar $c_p$. Expanding the double pole terms and using
$y/(1+y+y^2)=(y-y^2)/(1-y^3)$ proves \eqref{eq:cubdiag}.

\subsubsection*{Chamber coefficients}
The remaining extractions require only rational functions of
bounded degree. We give details of the finite identities used here.
In the formulas for $F_*$ and $T$ suppress the common formal factor
$\mathfrak b$ temporarily. For both functions $D'$ we obtain
\begin{equation}\label{eq:liftedges}
 D'(V,0)=\left.D'(V/y,y)\right|_{y=0}=\frac{5V}{3(1-V)^2},
 \qquad \left.D'(Vy,y)\right|_{y=0}=0.
\end{equation}
The same holds for $W$ with the factor $\mathfrak b$ restored,
since any mixed cubic involves at least two distinct directions
and at most one logarithm has nonzero limit on each edge.
For the diagonal of $T$, direct calculation gives
\[
 \Delta T=
 \frac{-2y(1-35y-124y^2-134y^3-124y^4-35y^5+y^6)}
 {9(1-y^2)^2(1+y+y^2)^2}.
\]
For verification, substitute the formulas preceding
\eqref{eq:cubdiag}, clear denominators and use
\[ \sum_{a\in\{1,y\}}\left.\partial_V((V-a)^2 T/V)\right|_{V=a} \]
for the diagonal. The poles in $V$ at $1,y$ have order at most
two and $T(0,y)=0$, directly after cancellation.
Thus for $m$ prime to six, $[y^m]\Delta T=52m/9-6\chi(m)$
by expansion. To reconstruct $W$ from $T$ add the term
of \eqref{eq:cubdiag} and restore
$\omega\sum_i c_i^3\mathcal C_p(P_i^3)/6$.
For odd $m$ the latter has diagonal coefficient $-10m/3$ since
the directions $X^2Y,XY^2$ can reach the diagonal by the opposite
axis only in even degrees. With the factor restored this gives
\begin{equation}\label{eq:Wdiag}
 [y^m]\Delta W=\tfrac{52}9m\mathfrak b+(c_p-6\mathfrak b)\chi(m)
 \qquad ((m,6)=1).
\end{equation}

For $F_*$ the following table describes the full chamber, still with
the common formal factor suppressed. Write $f(i,j)=9[X^iY^j]F_*$.
Then $f(i,j)=f(j,i)$ and $f(0,j)=15j$.
For $0<i\le j$ use one of the two decompositions
\[
 (i,j)=l(1,2)+h(0,1)\quad (2i\le j),\qquad
 (i,j)=l(1,2)+h(1,1)\quad (j<2i).
\]
In either case $f(i,j)=A l+C h$. In the first case $(A,C)$
equals $(72,30)$ for even $l$ and $(75,85)$ for odd $l$.
In the second case use
\[
\begin{array}{c|rrrrrr}
 l\backslash(h\bmod6)&0&1&2&3&4&5\\ \hline
 \text{even}&(72,48)&(-6,-4)&(126,84)&(-60,-40)&(126,84)&(-6,-4)\\
 \text{odd}&(75,-4)&(-9,48)&(129,32)&(-63,12)&(129,32)&(-9,48)
\end{array}
\]
Here is an exact coefficient test for this identity. Multiply
both candidate series by
\[
 D_6=\prod_{(a,b)\in\{(1,0),(2,1),(1,1),(1,2),(0,1)\}}
                   (1-X^{6a}Y^{6b})^2.
\]
For the table, split each nonnegative summation index into
classes modulo six, using $1,\ldots,6$ for a strictly positive
index and $0,\ldots,5$ otherwise. Summing the two geometric series
and their first derivatives gives a polynomial after multiplication
by $D_6$, of degree at most $60$ in each variable.
The same holds for the extracted function. Indeed its denominator
divides
$((1-X)(1-Y)(1-X^2Y)(1-XY^2)(1-X^2Y^2))^2$,
and the numerator with this denominator has degrees at most $12$
by \eqref{eq:trireduce} and the repeated terms.
Consequently equality through the square $0\le i,j\le60$
proves the rational identity. The script \texttt{verify\_lift.py}
checks this square using geometric series for the six binomial
factors, including both signs of $XY$. It also checks
\eqref{eq:liftedges} and the displayed numerator for $\Delta T$.

For $d=p^j$, $j\ge1$, the two directions in each symmetric pair give
\[
 9[y^d]\Delta(PF_*)=
 2\mathfrak b\sum_{\substack{1\le k<d\\p\nmid k}}
 \frac{f(d-k,d)-f(d-2k,d-k)}{k},
\]
where a negative index means zero. In this expression replace
each linear value divided by $k$ by its coefficient of $k$, since
$d=0$ in $\Fp$. Let $M(m)$ be twice the sum of these coefficients,
with the displayed signs, at a general positive $m$ prime to six,
including all $k<m$ and replacing $d$ by $m$. Removing multiples of
$p$ then yields
\begin{equation}\label{eq:PFdiag}
 9[y^d]\Delta(PF_*)=\mathfrak b(M(d)-M(d/p)),\quad
 M(m)=-52m+16+36\chi(m).
\end{equation}
Indeed simultaneous multiplication of $m,k$ by $p$ preserves the
chosen cone, the parity of $l$ and the class of $h$ up to sign
modulo six, so the coefficients are unchanged. To check $M$, for
$(i,j)=(m-ak,m-bk)$ with $(a,b)=(1,0),(2,1)$ split at
$k=m/(2a-b)$ and stop at $m/a$. In the second cone the coefficient
is $(a-b)A-(2a-b)C$ and in the first it is $-aA+(2a-b)C$.
On each interval these coefficients depend only on the residues
of $m,k$ modulo six. The count for $1\le k<m/u$ with
$k\equiv s\bmod6$, $1\le s\le6$, is
$1+\lfloor(\lfloor(m-1)/u\rfloor-s)/6\rfloor$.
The resulting sum is affine on each class of $m$ modulo $36$.
For a shorter verification, the first cone depends only on parity.
In the second cone for $(2,1)$ the class of $h=m-3k$ depends only
on parity of $k$ once $m$ is fixed. Thus the period for the
affine computation divides $12$. Substitution of the count gives
the claimed formula, also checked at all classes through $m=36$
in the script.

\subsubsection*{Returning to the residue}
For $d$ a power of $p$, reduce in characteristic $p$ and write
\[
 R^d=-\frac{V^d}{1-V^d}\,y^{-d}+1+V^d+O(y^d).
\]
For $D'=F_*,W,PF_*$ the functions are regular in $y$ at zero for
generic $V$. The coefficient $[y^d]D'$ is Laurent rational in $V$
with possible poles only at $0,1,\infty$. In the chamber inside
$V=1$ its lowest possible exponent is $-d$, and in the outside
chamber the highest is $d$. Indeed the two chambers permit
expansion in $(V,y/V)$ and $(1/V,Vy)$, respectively. Each
logarithm is regular there after inversion of large arguments,
and the same holds for the rational expressions above. For the
triple terms this can also be seen by writing
$\prod U_h^{-f_h}$ as $\prod U_h^{d_hx-f_h}$ on the exponent
vectors. All exponents in this representation are between zero
and one before the geometric denominators are expanded.

The residue at $V=1$ is the outside constant term minus the inside
constant term against $dV/V$. Expand $-V^d/(1-V^d)$ on the two
sides. Beside $[y^d]\Delta D'$ one obtains precisely the coefficient
of degree $d$ on each of the edges $V\mapsto V/y$ and $V\mapsto Vy$
in \eqref{eq:liftedges}, taking degree $-d$ on the latter.
For $F_*,W$ the two edges therefore contribute $5d\mathfrak b/3$
in total. The $y^0$ term contributes another $5d\mathfrak b/3$
by taking the residue of $(1+V^d)5\mathfrak b\,dV/(3(1-V)^2)$.
For $PF_*$ the two nonvanishing edge functions are multiplied by
$L(V)$, invariant under inversion. On either of them the relevant
coefficient for $p\mid d$ is
\[
 \frac{5\mathfrak b}3\sum_{\substack{0<k<d\\p\nmid k}}
                  \frac{d-k}{k}
 =\frac{5\mathfrak b}3\,\boldsymbol{1}_{d=p}\quad\text{in }\Fp.
\]
For the $y^0$ contribution this follows by taking the coefficient
of $V^{-d}$ at infinity, since the value at zero vanishes.

\begin{proof}[Proof of Proposition~\ref{propagateG}]
At $d=1$ the chamber table gives
$A(F_*,1)=(10/3-4/9)\mathfrak b=26\mathfrak b/9$.
By \eqref{eq:Wdiag},
$A(W,1)=(10/3+52/9-6)\mathfrak b+c_p=28\mathfrak b/9+c_p$.
To determine $c_p$ use only the independent coefficient evaluation
of Proposition~\ref{prop:cubtarget}. Indeed $L(Z)-\ell(Z)$ has
order at least $p+1$ at zero and the four directions in $X,Y$
have nonnegative exponents. Hence replacing $P$ by $\Pi$ does not
change $[X^pY^p]P^3\omega$. By \eqref{eq:cubtarget} we get
\[
 [y]\Delta(-\mathcal C_p(P^3\omega)/6)
 =-\tfrac16[X^pY^p]\Pi^3\omega=\tfrac{16}3\mathfrak b .
\]
Equation~\eqref{eq:cubdiag} at $m=1$ now gives $c_p=2\mathfrak b$.

Combining the edge contributions, the table for $f$, and
\eqref{eq:Wdiag}--\eqref{eq:PFdiag}, we obtain in $\Fp$
\begin{align*}
 A(F_*,1)&=\tfrac{26}9\mathfrak b,\qquad
 A(W,1)=\tfrac{46}9\mathfrak b,\\
 A(W,d)&=-4\mathfrak b\chi(d) &&(d=p^j,\ j\ge1),\\
 A(PF_*,d)&=\mathfrak b\left(\tfrac{82}9\boldsymbol{1}_{d=p}
               +4\chi(d)-4\chi(d/p)\right) &&(d=p^j,\ j\ge1).
\end{align*}
Thus $A(PF_*,d)=A(W,d/p)-A(W,d)$ for every $j\ge1$.
The right side of \eqref{eq:normalizedlift} telescopes to
$8\mathfrak b$ for every height. Division by $-6$ proves the claim.
\end{proof}

\begin{proof}[Second proof of the last two formulas in Theorem~\ref{mainG}]
Proposition~\ref{propagateG} proves the formula at arbitrary height.
At height one it gives the first line below. Subtraction of the
identity of Proposition~\ref{harmG} gives the second line.
\begin{align*}
 \mathcal L_p &\equiv-4p^3\mathcal B_{p-3}/3\pmod{p^4},\\
 p^2\mathcal T_p &\equiv(3-4/3)p^3\mathcal B_{p-3}\pmod{p^4}.
\end{align*}
Division by $p^2$ gives the harmonic formula.
\end{proof}
\section{Code and reproducibility}
The reference archive for the six manuscripts contains the programs and records for this work; see the reproducibility supplement at Zenodo~\cite{zenodo2026}.

The companion programs use Python 3 with assertions enabled. Finite certificates are identified separately from numerical tests of particular primes and lengths.
\subsection*{The cubic Franel sum}
Run \texttt{python3 check61.py}. For the $24$ primes from $5$ through $101$, the program extracts the finite logarithm coefficients, checks the vanishing of $\mathcal C(f^{p-1}E)$ modulo $p$ and tests the congruences of the one-variable slice at orders $p$ and $p^2$. It also checks the original sums at $n=1,2,3$ for all $25$ odd primes through $101$. The argument in Proposition~\ref{nodal61} uses no numerical bound.

Run \texttt{python3 verify\_height61.py} with SymPy. The script verifies the rational identities for the pencil of lines and the two small valuation tables at $3$. It then checks Proposition~\ref{strong61} independently by expanding the three binomials for $p=3,5,7,11,13,17,19$, with $n=ap^h$, $1\le a\le4$, $p\nmid a$, $pn\le730$, and maximum heights $4,3,2,1,1,1,1$, respectively. It uses the origin and six offsets, both unscaled and multiplied by $p^h$, when inside the possible support. The modulus is $p^{2+2v_p(\gcd(n,i,j))}$ at offset $(i,j)$.

Run \texttt{python3 verify\_cubic61.py} with SymPy to check the
coordinates, differential and twelve determinant ratios in the proof
of Proposition~\ref{strongG}. For $q=5,25,125,7,49,11,13$ it expands
the coefficient of $-E/B$ directly from the three factors at
$(M,N)=(mq,nq)$, $1\le m\le3$, $-m\le n\le2m+2$. All $189$
coefficients vanish modulo their respective $q$. The script also sums
the original Catalan expression for all $5\le p\le31$ and $pn\le750$,
checking divisibility by $p^{3+3v_p(n)}$.

Run \texttt{python3 verify\_harmonic61.py} with SymPy. For each prime
$5\le p\le199$ the script checks the exact transformation
\eqref{aperyG}, the two congruences in Proposition~\ref{harmG} and
the two equivalent predicted residues separately, using the original
Catalan sums, Ap\'ery numbers and Bernoulli numbers.
For $p\ge7$ it also checks the next digit \eqref{strongharmG} using
successive partial sums for $D_k$.

\subsection*{Finite dilogarithms}
With Python and SymPy run the following scripts with assertions enabled:
\begin{verbatim}
python3 check_h261.py
python3 dilog61.py
python3 third_digit.py
\end{verbatim}
The first checks the exact reduction in Proposition~\ref{h261} and
the original statement through $199$. The second computes the residues
and the cyclotomic table in Proposition~\ref{dilog61} and checks the
test and the original formula through $101$. The third verifies the
thirty coefficients of the final quadratic-field certificate in
Proposition~\ref{p361}. It determines the orders by factoring the
rational functions, forms the Taylor evaluation using $J$, and
subtracts the specified seven functional identities, duplication and
the evaluation at two. Each output has the same stem with suffix
\texttt{.txt}. Only the exact identities enter the proofs.

\subsection*{The two Bernoulli evaluations}
Run \texttt{python3 six.py} with SymPy. It constructs the 990
rows of Section~\ref{oneG}, multiplies the 233 indicated rows by
the printed integers and subtracts nine times the stated target.
It checks all 253 coordinates exactly over the rationals, with
denominators supported at two and three. The certificate is part
of the proof. Run \texttt{python3 digit.py} for independent checks
of the interior expansion against the binomial squares and the
original Catalan sum at small primes.
Run \texttt{python3 height\_certificate.py} with assertions enabled.
It tests the rational slopes in the mixed term and the two increment
rows of Section~\ref{heightG61}, then checks selected cubic
coefficients, horizontal convolutions and harmonic cutoffs by
modular arithmetic. The records are \texttt{six.txt},
\texttt{digit.txt} and \texttt{height\_certificate.txt}.
An independent expansion by \texttt{python3 audit61.py} checks
$1137$ entries of the quadratic convolution, testing divisibility
and, away from the exceptional lines, the explicit residue. It also
checks $1686$ terms of the square expansion. The counts are in
\texttt{audit61.txt}. The general argument for propagation uses the formula for each
coefficient and the period sums, independently of the number
of prime powers checked.

\subsection*{Higher prime powers}
Run \texttt{python3 heights.py 150000}. The program evaluates an integer recurrence, compares its initial terms with the defining binomial sum and checks the normalized residue in Proposition~\ref{allG61} for all $99$ pairs $(p,r)$ with $p>3$, $r\ge2$ and $p^r\le150000$. The resulting table is \texttt{heights.csv}.

\subsection*{The second proof}
For Sections~\ref{sec:cubtarget} and \ref{sec:propagate}, run
the following programs with assertions enabled and with SymPy and
\texttt{python-flint} installed.
\begin{verbatim}
python3 grid_cubic.py
python3 controls.py
python3 verify_lift.py
\end{verbatim}
The first program computes the rational certificate and prints its
nonzero coefficients with zero-based column labels. The second
independently compares the raw truncated cube, the two edge sums and
all relations for every prime from $5$ to $103$. The third verifies the
rational identities in the propagation proof.

\subsection*{Provenance statement}
ChatGPT and OpenAI Codex assisted with mathematical exploration, the development
of the arguments, drafting, restructuring and computational checks. This
manuscript is intended for author and independent review. No formal
verification or independent human validation is claimed.

\end{document}